\documentclass[11pt]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,decorations.pathreplacing}
\usepackage{booktabs,array}
\usepackage{aliascnt}
\usepackage[hidelinks]{hyperref}
\usepackage[capitalise,nameinlink]{cleveref}
\usepackage{url}
\makeatletter\g@addto@macro{\UrlBreaks}{\do\_\do\.\do\/\do\-}\makeatother
\DeclareUrlCommand\lean{\urlstyle{tt}}
\hypersetup{pdftitle={When can one observer hear everyone? Causal Helly numbers, and a vacuum universe where they never settle},pdfauthor={John Tripodo},pdfsubject={Causal Helly numbers}}

\newtheorem{theorem}{Theorem}[section]
\newaliascnt{proposition}{theorem}
\newtheorem{proposition}[proposition]{Proposition}
\aliascntresetthe{proposition}
\crefname{proposition}{proposition}{propositions}
\Crefname{proposition}{Proposition}{Propositions}
\newaliascnt{lemma}{theorem}
\newtheorem{lemma}[lemma]{Lemma}
\aliascntresetthe{lemma}
\crefname{lemma}{lemma}{lemmas}
\Crefname{lemma}{Lemma}{Lemmas}
\newaliascnt{corollary}{theorem}
\newtheorem{corollary}[corollary]{Corollary}
\aliascntresetthe{corollary}
\crefname{corollary}{corollary}{corollarys}
\Crefname{corollary}{Corollary}{Corollarys}
\theoremstyle{definition}
\newaliascnt{definition}{theorem}
\newtheorem{definition}[definition]{Definition}
\aliascntresetthe{definition}
\crefname{definition}{definition}{definitions}
\Crefname{definition}{Definition}{Definitions}
\newaliascnt{remark}{theorem}
\newtheorem{remark}[remark]{Remark}
\aliascntresetthe{remark}
\crefname{remark}{remark}{remarks}
\Crefname{remark}{Remark}{Remarks}
\newaliascnt{example}{theorem}

\aliascntresetthe{example}
\crefname{example}{example}{examples}
\Crefname{example}{Example}{Examples}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Sph}{\mathbb{S}}
\newcommand{\dS}{\mathrm{dS}}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\gd}{\operatorname{gd}}
\newcommand{\arsinh}{\operatorname{arsinh}}
\newcommand{\artanh}{\operatorname{artanh}}

\newcommand{\ip}[2]{\langle #1,#2\rangle}

\title{When can one observer hear everyone?\\[2pt]
\large Causal Helly numbers, and a vacuum universe where they never settle}
\author{John Tripodo\thanks{ORCID: \href{https://orcid.org/0009-0006-9180-4953}{0009-0006-9180-4953}.}}
\date{30 November 2026.}

\begin{document}
\maketitle

\begin{abstract}
Place finitely many events on a spacelike slice of a spacetime. When is there a single event
that lies in the causal future of all of them, so that one observer can receive a signal from
each? We call the least $k$ for which ``every subfamily of at most $k$ events has a common future'' already
guarantees ``all of them do'' the \emph{causal Helly number} of the slice, and we also use it for
experiments of fixed duration, measured in the proper time of the chosen comoving observers,
in which the common receiver must be reached before the deadline. Our main result is that this number need not settle down, even in vacuum. On one fixed
Kasner torus, a Ricci-flat $3+1$ universe with no matter, experiments that each last one unit of
comoving proper time have causal Helly number exactly $4$ and infinite Helly number on alternating
intervals, infinitely often, for an explicit orientation of the Kasner axes; for almost every orientation the number is
eventually $4$. For spacetimes conformal to an ultrastatic one, with complete spatial metric and finite future conformal time, the
question reduces to equal open balls of the optical radius. On round spheres the finite values are
classical, by work of Robinson and Molnár, and a short argument with complements gives an infinite
value for every radius strictly between a hemisphere and $\pi$. For global de Sitter space $\dS_4$ this gives the full answer slice by
slice: the causal Helly number is infinite on every contracting slice, equal to $5$ from the
central slice up to proper time $\tfrac{\ell}{2}\log\tfrac53$, and equal to $4$ afterwards. We also
show that the infinite phase occurs on an expanding slice of a nonsingular closed universe filled
with radiation and a positive cosmological constant, that compact flat quotients of de Sitter admit
obstructions of every size, and that squashing the Hopf fibres of the central slice by any factor
$\tau\in[1/\sqrt2,1)$ makes its causal Helly number infinite. The phase diagrams of the round
spheres and of de Sitter space, and both phases of the Kasner theorem in the causal reach-set
model, are verified in Lean~4 with Mathlib; Section~7 specifies the remaining geometric and
Lorentzian inputs.
\end{abstract}

\section{Introduction}

\paragraph{The observer question.}
In a spacetime $(M,g)$ the causal future $J^+(p)$ of an event $p$ is the set of events that a
signal travelling no faster than light can reach from $p$. An event $q$ in the \emph{common
future} $J^+(p_1)\cap\dots\cap J^+(p_n)$ is a place where one observer can, in principle, have
received a message from each of $p_1,\dots,p_n$. In an expanding universe with a cosmological
horizon this can fail: two events far enough apart on the same time slice may never have a
common future, because the space between them grows faster than light can cross it.

A natural question for an observer is therefore not only \emph{whether} a given family of events
can be heard together, but how much of that can be checked locally. Suppose every pair has a
common future. Must every triple? If every $k$ of the events can be heard together, must all of
them? This is a Helly-type question, and the answer depends both on the geometry of space and on
the moment at which the events are placed.

\paragraph{The invariant.}
For a spacelike slice $\Sigma$ we define the \emph{causal Helly number} $h(M,\Sigma)$ as the
least $k\in\mathbb N\cup\{\infty\}$ such that any finite set of events on $\Sigma$ whose
subsets of at most $k$ elements all have a common future has a common future itself
(\cref{def:helly}). Equivalently, $h$ is the largest size of a family of events that cannot be
heard together although every proper subfamily can, or $\infty$ if such families have unbounded
size, and $1$ if there are none. A large causal Helly number means that the obstruction to hearing a group of events can be
genuinely global: it is invisible in every proper subgroup. For an experiment of fixed duration
$\Delta$ we use the same definition but only count receivers reached before time $t_0+\Delta$,
and write $h_\Delta$.

\paragraph{The main result: a universe that never settles.}
In the de Sitter examples below, $h$ is governed by a finite conformal time and, once a model has
entered its last phase, it stays there. That is not forced. Consider the Kasner torus
$M_n=(0,\infty)\times\R^3/2\Z^3$ with metric
$-dt^2+t^{-2/3}(dx\cdot n)^2+t^{4/3}\bigl(|dx|^2-(dx\cdot n)^2\bigr)$, a Ricci-flat solution with
no matter, a fixed spatial lattice and fixed Kasner exponents and axis orientation. Comoving observers
measure proper time by $t$, and we give every experiment the same proper waiting time, one unit.
For an explicit orientation $n$, built from the Liouville number $\sum10^{-i!}$, we show that
$h_1(M_n,\Sigma_t)=\infty$ and $h_1(M_n,\Sigma_t)=4$ on interlaced families of time intervals
tending to infinity (\cref{thm:kasner}): in one unchanging vacuum universe, whether every group of
events can be certified by its subgroups of four keeps switching on and off forever. For almost
every orientation the answer is eventually always $4$ (\cref{prop:kasner-typical}). The reason is
that over one unit of proper time the region reachable from an event is a thin needle along $n$,
and whether that needle contains a half-period of the torus depends on how well $n$ is
approximated by integer directions at the needle's current scale (\cref{lem:four,lem:two-sheet}).

\paragraph{Optical balls and de Sitter space.}
For spacetimes conformal to an ultrastatic metric $-d\eta^2+\sigma$ on a finite conformal-time
interval, the common future of events on a slice $\eta=\eta_0$ projects onto the intersection of
open $\sigma$-balls of radius $R=\sup\eta-\eta_0$, the \emph{optical radius} (\cref{prop:reduction}).
So $h$ is a Helly number of equal open balls. On the round sphere $\Sph^d$, $d\ge2$, its value for
every radius is (\cref{thm:sphere}):
\[
H_d(R)=\begin{cases}
d+1,& 0<R\le\arccos\frac1{d+1},\\[2pt]
d+2,&\arccos\frac1{d+1}<R\le\frac\pi2,\\[2pt]
\infty,&\frac\pi2<R<\pi,\\[2pt]
1,&R\ge\pi.
\end{cases}
\]
The finite regimes are classical. For closed caps they are Molnár's Satz~III together with
Robinson's corollary and Molnár's sharpness example (\cite{Molnar57}), and
Robinson's Theorems~5 and~6 for $d=2$ (\cite{Robinson42}); at $R=\pi/2$ the value $d+2$ is also the open-hemisphere
theorem of Gordan and Carath\'eodory. The open-ball endpoints follow by approximating $R$ from
below. The infinite regime $\pi/2<R<\pi$ is an elementary baseline: passing to complements, it
amounts to irredundant covers of the sphere by congruent small caps, built from a ring of caps
that each barely reach a fixed great circle. We include short self-contained proofs of
all four regimes because the open/closed conventions at each endpoint matter for the causal
application.

For global de Sitter space with radius $\ell$ and global time $T$ (\cref{thm:dS}):
\[
h(\dS_4,\Sigma_T)=\begin{cases}
\infty,& T<0,\\
5,& 0\le T<\tfrac\ell2\log\tfrac53,\\
4,& T\ge\tfrac\ell2\log\tfrac53.
\end{cases}
\]
The jump from $\infty$ to $5$ happens exactly at the moment of minimal size, the central slice.
On that slice the theorem is the open-hemisphere theorem in $\R^4$, and we have verified it in the
Lean proof assistant (\cref{sec:formal}).

Three further results show how sensitive the de Sitter picture is.
\begin{itemize}
\item \emph{Expansion does not prevent the infinite phase.} In the nonsingular closed
radiation-plus-$\Lambda$ universe of Ellis and Maartens~\cite{EllisMaartens04}, which expands
at every moment and whose matter is a radiation fluid satisfying the null, weak, dominant and
strong energy conditions (with the cosmological constant included, the strong energy condition
fails, as it must for an accelerating model), the causal Helly number passes
through $1$, $\infty$, $5$ and $4$ (\cref{cor:emergent}).
\item \emph{Topology matters.} For every $n$, a toroidal quotient of the flat de Sitter chart
has causal Helly number at least $n$ on a fixed slice (\cref{thm:torus}).
\item \emph{Anisotropy destroys the central value.} In the conformally ultrastatic toy model of
\cref{sec:berger}, if the Hopf fibres of the central $\Sph^3$ are
squashed by any factor $\tau\in[1/\sqrt2,1)$, the causal Helly number of the central slice is
infinite, and so is that of a band of later slices whose width is given by an explicit
equation (\cref{thm:berger-infinite}). The proof replaces the protected great circle of the round
case by a short horizontal arc on which the distance function is strictly concave.
\end{itemize}

\paragraph{Why Helly numbers are a natural observer question.}
Helly's theorem~\cite{Helly23} says that for convex sets in $\R^d$ a global intersection is
certified by intersections of $d+1$ at a time. In causal language, if futures behaved like
convex sets then ``hearability'' of a group of events would be certified by small subgroups, with
a bound depending only on dimension. Our results say that this local-to-global principle holds
on and after the central slice of de Sitter space, and fails completely before it, because the
optical balls are then larger than hemispheres and stop being convex in the spherical sense. We
think of $h$ as a coarse, coordinate-free measure of how ``global'' the causal structure of a
slice is.

\paragraph{Organisation.}
\Cref{sec:def} defines $h$ and proves the reduction to optical balls. \Cref{sec:sphere}
computes the equal-ball Helly numbers of round spheres. \Cref{sec:dS} applies them to de
Sitter space and its relatives. \Cref{sec:kasner} proves the main result on the Kasner torus.
\Cref{sec:berger} treats squashed Hopf fibres.
\Cref{sec:formal} describes the formal verification and the computations, and the appendix
collects exact values.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1.15cm,y=1cm,>=Stealth]
  % phase bands above the time axis
  \fill[red!12] (-4.5,0.3) rectangle (0,1.3);
  \fill[blue!25] (0,0.3) rectangle (0.2554,1.3);
  \fill[green!12] (0.2554,0.3) rectangle (4.6,1.3);
  \node at (-2.25,0.8) {$h=\infty$};
  \node at (2.4,0.8) {$h=4$};
  \node[font=\small] (five) at (0.9,1.75) {$h=5$};
  \draw[->,thin] (five) -- (0.13,1.2);
  \draw[thick] (0,0.3)--(0,1.3);
  \node[font=\small,anchor=east] at (-0.05,1.75) {central slice};
  % time axis
  \draw[->] (-4.6,0) -- (4.8,0) node[right] {$T/\ell$};
  \foreach \x in {-4,-2,0,2,4} \draw (\x,0.08)--(\x,-0.08) node[below] {\small$\x$};
  % optical radius plot on its own axes
  \begin{scope}[yshift=-3.9cm]
    \draw[->] (-4.6,0) -- (4.8,0) node[right] {$T/\ell$};
    \draw[->] (-4.6,0) -- (-4.6,2.75) node[above] {\small $R(T)$};
    \foreach \y/\l in {1.178/{\pi/2},2.356/{\pi}} {
      \draw[dotted] (-4.6,\y) -- (4.6,\y);
      \node[font=\scriptsize,anchor=east] at (-4.6,\y) {$\l$};}
    \draw[dotted] (-4.6,{0.75*1.318116}) -- (4.6,{0.75*1.318116});
    \node[font=\scriptsize,anchor=west] at (4.6,{0.75*1.318116}) {$\arccos\frac14$};
    \draw[thick,domain=-4.5:4.6,samples=150,smooth]
       plot (\x,{0.75*2*atan(exp(-\x))*pi/180});
    \draw[dashed,gray] (0,0)--(0,2.6);
    \draw[dashed,gray] (0.2554,0)--(0.2554,2.6);
  \end{scope}
  \draw[dashed,gray] (0,-0.1)--(0,-1.3);
  \draw[dashed,gray] (0.2554,-0.1)--(0.2554,-1.3);
\end{tikzpicture}
\caption{Causal Helly number of the slices $\Sigma_T$ of global $\dS_4$ (top) and the optical
radius $R(T)=2\arctan e^{-T/\ell}$ that controls it (bottom). The infinite phase is exactly the
set of slices whose optical balls are larger than hemispheres ($R>\pi/2$); the value $5$ holds
for $0\le T<\frac\ell2\log\frac53\approx0.255\,\ell$, where $\arccos\frac14<R\le\pi/2$.}
\label{fig:phase}
\end{figure}

\section{Definition and reduction to optical balls}\label{sec:def}

Let $(M,g)$ be a time-oriented Lorentzian manifold and $\Sigma\subset M$ a spacelike
hypersurface. For $P\subset\Sigma$ finite write $J^+(P)=\bigcap_{p\in P}J^+(p)$. Throughout,
futures are taken inside $M$ itself: points added at a conformal boundary do not count.

\begin{definition}\label{def:helly}
The \emph{causal Helly number} $h(M,\Sigma)\in\{1,2,\dots\}\cup\{\infty\}$ is the least $k$ such
that for every finite $P\subset\Sigma$: if $J^+(Q)\neq\emptyset$ for every $Q\subseteq P$ with
$|Q|\le k$, then $J^+(P)\ne\emptyset$.
\end{definition}

A finite $P$ is \emph{minimally infeasible} if $J^+(P)=\emptyset$ but $J^+(Q)\ne\emptyset$ for
every proper $Q\subsetneq P$. Directly from the definition, $h$ is the supremum of the sizes of
minimally infeasible families (and $h=1$ if there are none). The same convention defines the
Helly number $H(\mathcal F)$ of any family $\mathcal F$ of sets: the least $k$ such that a
finite subfamily with all $\le k$-fold intersections nonempty has nonempty intersection.

\paragraph{Conformally ultrastatic spacetimes.}
Let $(S,\sigma)$ be a complete Riemannian manifold, $I=(\eta_-,\eta_+)$ with
$-\infty\le\eta_-<\eta_+<\infty$, and $\Omega>0$ smooth on $I\times S$. Consider
\begin{equation}\label{eq:conformal}
M=I\times S,\qquad g=\Omega^2\bigl(-d\eta^2+\sigma\bigr).
\end{equation}
We time-orient $M$ by $\partial_\eta$. For the slice $\Sigma_{\eta_0}=\{\eta_0\}\times S$ define the \emph{optical radius}
$R=\eta_+-\eta_0$, and write $B(x,R)$ for the open $\sigma$-ball.

\begin{proposition}\label{prop:reduction}
For $x\in S$, the projection of $J^+(\eta_0,x)$ to $S$ is $B(x,R)$. For finite
$P\subset S$, the events $\{\eta_0\}\times P$ have a common future in $M$ if and only if
$\bigcap_{x\in P}B(x,R)\ne\emptyset$. Hence
\[
h(M,\Sigma_{\eta_0})=H\bigl(\{B(x,R):x\in S\}\bigr)=:H(S,\sigma,R).
\]
\end{proposition}

\begin{proof}
Causal curves are unchanged by a conformal factor~\cite{HawkingEllis}, so we may take $g=-d\eta^2+\sigma$. A future
causal curve from $(\eta_0,x)$ to $(\eta,y)$ has spatial $\sigma$-length at most $\eta-\eta_0$,
so $d_\sigma(x,y)\le\eta-\eta_0$. Conversely, by completeness there is a minimizing
$\sigma$-geodesic from $x$ to $y$, and running along it at unit speed and then waiting gives a
causal curve whenever $d_\sigma(x,y)\le\eta-\eta_0$. Hence
$J^+(\eta_0,x)=\{(\eta,y):\eta_0\le\eta<\eta_+,\ d_\sigma(x,y)\le\eta-\eta_0\}$, whose
projection is $\bigcup_{\eta<\eta_+}\bar B(x,\eta-\eta_0)=B(x,R)$. If $y$ lies in all the
balls, the event $\bigl(\eta_0+\max_{x\in P}d_\sigma(x,y),\,y\bigr)$ lies in $M$ and in every
future; conversely a common future event projects to a common point.
\end{proof}

The strict inequality is essential: an event that could only be reached ``at'' $\eta=\eta_+$ is
on the conformal boundary, not in $M$. Since $H$ is invariant under isometries, it depends only
on $(S,\sigma)$ and $R$.

\section{Equal open balls on round spheres}\label{sec:sphere}

Let $\Sph^d\subset\R^{d+1}$ be the unit sphere with its round metric and write
$H_d(R)=H(\Sph^d,\text{round},R)$. Put $m=d+1$ and $c=\cos R$. Then
$B(p,R)=\{x\in\Sph^d:\ip{x}{p}>c\}$ for $0<R<\pi$.

\begin{theorem}\label{thm:sphere}
For every $d\ge2$,
\[
H_d(R)=d+1\ (0<R\le\arccos\tfrac1{d+1}),\quad
d+2\ (\arccos\tfrac1{d+1}<R\le\tfrac\pi2),\quad
\infty\ (\tfrac\pi2<R<\pi),\quad
1\ (R\ge\pi).
\]
\end{theorem}

The finite regimes are due to Robinson~\cite{Robinson42} and Molnár~\cite{Molnar57} for closed
caps. They pass to open balls because finitely many open $R$-balls have a common point exactly
when the closed $\rho$-caps with the same centres do for some $\rho<R$, and the simplex examples
below give the lower bounds. We give self-contained proofs of all four
regimes, which occupy the rest of this section. For finite $P\subset\Sph^d$ let
$K=\conv P$ and $\delta(P)=\min_{v\in K}|v|$.

\begin{lemma}[nearest-point criterion]\label{lem:nearest}
Let $0<R\le\pi/2$. Then $\bigcap_{p\in P}B(p,R)\ne\emptyset$ if and only if $\delta(P)>c$.
\end{lemma}

\begin{proof}
If $\delta=\delta(P)>c\ge0$, let $v\in K$ be the nearest point to $0$. Then
$\ip{k}{v}\ge|v|^2$ for all $k\in K$, so $x=v/|v|$ satisfies $\ip{x}{p}\ge\delta>c$ for all
$p\in P$. Conversely, if $\ip{x}{p}>c$ for all $p\in P$ then, by linearity and compactness,
$\min_{v\in K}\ip{x}{v}>c$, and $|v|\ge\ip{x}{v}$.
\end{proof}

\begin{proof}[Proof of \cref{thm:sphere}, finite regimes]
Let $0<R\le\pi/2$, so $c\ge0$.

\emph{Upper bound $m+1$.} If $\delta(P)\le c$, Carath\'eodory's theorem writes the nearest
point of $K$ as a convex combination of at most $m+1$ points of $P$; that subfamily $Q$ has
$\delta(Q)\le c$ and is infeasible. So minimally infeasible families have at most $m+1$
elements.

\emph{Upper bound $m$ when $c\ge1/m$.} Let $P=\{p_0,\dots,p_m\}$ be minimally infeasible. If
$K$ is not $m$-dimensional, Carath\'eodory in its affine hull uses at most $m$ points,
contradicting minimality; so $K$ is an $m$-simplex. If $0\notin K$, the nearest point lies on a
facet, spanned by $m$ of the points, again a contradiction. If $0\in K$, write
$0=\sum\lambda_ip_i$ with $\lambda_i\ge0$, $\sum\lambda_i=1$; minimality forces all
$\lambda_i>0$. Pick $j$ with $\lambda_j\le\frac1{m+1}$. Then
\[
v_j=\sum_{i\ne j}\frac{\lambda_i}{1-\lambda_j}p_i=-\frac{\lambda_j}{1-\lambda_j}p_j
\in\conv(P\setminus\{p_j\}),\qquad |v_j|\le\frac1m\le c,
\]
so $P\setminus\{p_j\}$ is already infeasible, a contradiction.

\emph{Lower bound $m+1$ when $c<1/m$.} Let $p_0,\dots,p_m$ be the vertices of a regular simplex
inscribed in $\Sph^d$, so $\sum p_i=0$ and $\delta=0\le c$. For each $j$, the nearest point of
$\conv(P\setminus\{p_j\})$ is its centroid $-p_j/m$, of norm $1/m>c$. So every $m$ of the
balls meet and all $m+1$ do not.

\emph{Lower bound $m$ for $0<R<\pi/2$.} Let $u_1,\dots,u_m$ be a regular simplex in $\R^{m-1}$
($\sum u_i=0$, $\ip{u_i}{u_j}=-\frac1{m-1}$ for $i\ne j$) and
$p_i(\alpha)=(\sin\alpha\,u_i,\cos\alpha)\in\Sph^d$. The full family has $\delta=\cos\alpha$.
Omitting $p_j$, the remaining $u_i$ all have component $-\frac1{m-1}$ along $u_j$, and their
centroid attains it, so
$\delta_{\rm omit}(\alpha)=\bigl(\cos^2\alpha+\sin^2\alpha/(m-1)^2\bigr)^{1/2}>\cos\alpha$. For
$\alpha>R$ close enough to $R$ we get $\delta_{\rm full}<c<\delta_{\rm omit}$.

The four bounds give $H_d=m$ for $c\ge1/m$ and $H_d=m+1$ for $0\le c<1/m$.
\end{proof}

\begin{proof}[Proof of \cref{thm:sphere}, infinite regime]
Let $\pi/2<R<\pi$ and $\varepsilon=\pi-R\in(0,\pi/2)$. The complement of $B(p,R)$ is the closed
cap $C(-p)=\{x:d(x,-p)\le\varepsilon\}$. So a family of sources is infeasible iff the closed
$\varepsilon$-caps about their antipodes cover $\Sph^d$, and minimally infeasible iff that cover is
irredundant. We build irredundant covers with arbitrarily many caps.

Fix a great circle $E=\{e(\theta)\}$ and a unit vector $u\perp E$ (here $d\ge2$ is used). Let
$n$ be large with $\beta=\frac{3\pi}{2n}<\varepsilon$, put $\theta_j=2\pi j/n$, choose
$\alpha\in(0,\varepsilon)$ with $\cos\alpha=\cos\varepsilon/\cos\beta$, and
$q_j=\cos\alpha\,e(\theta_j)+\sin\alpha\,u$. Since $\ip{q_j}{e(\theta)}=\cos\alpha\cos(\theta-\theta_j)$,
the cap $C_j$ about $q_j$ meets $E$ in the closed arc $|\theta-\theta_j|\le\beta$.

(i) Because $\beta>\pi/n$, the interiors of the $C_j$ cover $E$, hence an open neighbourhood $U$
of $E$.
(ii) Because $\beta<2\pi/n$, the point $e(\theta_j)$ lies in $C_j$ and in no other $C_k$.
(iii) Every $y\notin E$ lies in the interior of an $\varepsilon$-cap disjoint from $E$: write
$y=\cos s\,e(\theta)+\sin s\,w$ with $0<s\le\pi/2$ and $w\perp E$ a unit vector, choose
$\lambda\in(\varepsilon,\pi/2]$ with $|\lambda-s|<\varepsilon$, and take the centre
$\cos\lambda\,e(\theta)+\sin\lambda\,w$, at distance $\lambda>\varepsilon$ from $E$.
By compactness finitely many caps as in (iii) cover $\Sph^d\setminus U$. Together with
$C_1,\dots,C_n$ they cover $\Sph^d$; discard redundant background caps. By (ii) and (iii) none of
the $C_j$ can be discarded, so we obtain an irredundant cover with at least $n$ caps. Hence
$H_d(R)=\infty$.
\end{proof}

\begin{proof}[Proof of \cref{thm:sphere}, $R\ge\pi$]
For $R>\pi$ every ball is $\Sph^d$; for $R=\pi$, $B(p,\pi)=\Sph^d\setminus\{-p\}$ and finitely
many such sets always meet.
\end{proof}

\begin{remark}
In the infinite regime the balls contain antipodal pairs and are not spherically convex, which is
why spherical Helly theorems for convex sets do not apply. Equally spaced sources on a great
circle alone do not give minimally infeasible families when $d\ge2$; the displaced centres
$q_j$ and the private witnesses $e(\theta_j)$ are what make every cap essential.
\end{remark}

\section{De Sitter space and its relatives}\label{sec:dS}

Global $\dS_4$ of radius $\ell$ is $\R\times\Sph^3$ with
$g=\ell^2\bigl(-d\tau^2+\cosh^2\tau\,d\Omega_3^2\bigr)$ and global time $T=\ell\tau$. With
conformal time $\eta=\gd\tau=2\arctan(e^\tau)-\pi/2\in(-\pi/2,\pi/2)$ one has
$\cosh\tau=1/\cos\eta$ and $g=\frac{\ell^2}{\cos^2\eta}\bigl(-d\eta^2+d\Omega_3^2\bigr)$, which is
of the form \eqref{eq:conformal} with $\eta_+=\pi/2$. The optical radius of $\Sigma_T$ is
\begin{equation}\label{eq:RdS}
R(T)=\frac\pi2-\gd\frac T\ell=2\arctan e^{-T/\ell}.
\end{equation}

\begin{theorem}\label{thm:dS}
$h(\dS_4,\Sigma_T)=\infty$ for $T<0$, $=5$ for $0\le T<\frac\ell2\log\frac53$, and $=4$ for
$T\ge\frac\ell2\log\frac53$.
\end{theorem}

\begin{proof}
By \cref{prop:reduction}, $h=H_3(R(T))$. $R$ decreases from $\pi$ to $0$, with $R(0)=\pi/2$.
$R(T)=\arccos\frac14$ means $\sin\gd(T/\ell)=\tanh(T/\ell)=\frac14$, i.e.
$T=\ell\artanh\frac14=\frac\ell2\log\frac53$. Apply \cref{thm:sphere} with $d=3$.
\end{proof}

On the central slice the statement is the open-hemisphere theorem of
Gordan~\cite{Gordan1873} and Carath\'eodory~\cite{Caratheodory11}: unit vectors in $\R^4$ lie in an
open hemisphere iff every subfamily of at most five of them does.

\begin{corollary}[explicit witness]\label{cor:witness}
On the central slice the five events at $e_1,e_2,e_3,e_4$ and $-\frac12(e_1+e_2+e_3+e_4)$ have no
common future, while every four of them do.
\end{corollary}

\begin{proof}
The five unit vectors have $0$ as a strictly positive convex combination, so they lie in no open
hemisphere. Removing $-\frac12\sum e_i$ leaves vectors in the open hemisphere about
$\sum e_i$; removing $e_j$ leaves vectors in the open hemisphere about $-e_j+\varepsilon\sum_{i\ne j}e_i$ for small $\varepsilon>0$.
\end{proof}

\paragraph{An expanding universe with an infinite phase.}
The infinite phase in \cref{thm:dS} lies in the contracting half of de Sitter space. It is not a
feature of contraction.

\begin{corollary}\label{cor:emergent}
Let $M=\R\times\Sph^3$ with $g=-dt^2+a(t)^2d\Omega_3^2$, $a(t)=\frac1{\sqrt2}\sqrt{1+e^{2t}}$ and
$\Lambda=3$. This is the closed emergent universe of Ellis and Maartens~\cite{EllisMaartens04}:
$\dot a>0$ for all $t$, and the non-$\Lambda$ stress is a radiation fluid with
$8\pi G\rho=3/(4a^4)$ and $p=\rho/3$, satisfying the null, weak, dominant and strong energy
conditions. Its optical radius is $R(t)=\sqrt2\arsinh(e^{-t})$, and
\[
h(M,\Sigma_t)=\begin{cases}1,&t\le t_\pi,\\ \infty,&t_\pi<t<t_{\pi/2},\\ 5,& t_{\pi/2}\le t<t_*,\\ 4,&t\ge t_*,\end{cases}
\qquad t_\rho:=-\log\sinh\tfrac{\rho}{\sqrt2},\ t_*:=t_{\arccos(1/4)}.
\]
\end{corollary}

\begin{proof}
The Friedmann equation $\dot a^2/a^2+1/a^2=\frac{8\pi G}3\rho+\frac\Lambda3$ gives
$8\pi G\rho=3/(1+e^{2t})^2=3/(4a^4)$, and the acceleration equation then gives $p=\rho/3$.
With $u=e^{-s}$, $R(t)=\int_t^\infty\frac{ds}{a(s)}=\sqrt2\int_0^{e^{-t}}\frac{du}{\sqrt{1+u^2}}=\sqrt2\arsinh e^{-t}$,
which decreases from $\infty$ to $0$. Apply \cref{prop:reduction} and \cref{thm:sphere}.
\end{proof}

So along a single monotone expansion driven by radiation and a positive cosmological constant, the causal Helly number jumps from
$1$ to $\infty$ and then drops to a dimension-bounded value.

\paragraph{Compact flat quotients.}
\begin{theorem}\label{thm:torus}
Let $H>0$, $n\ge3$ and $M_n=\R\times T^3$ with $g=-dt^2+e^{2Ht}(dx^2+dy^2+dz^2)$, where the
$x$-circle has comoving length $L_n=\frac{4n}{(2n-3)H}$ and the other two lengths are arbitrary.
This is a quotient of the flat chart of de Sitter space, hence a solution of the vacuum Einstein
equations with $\Lambda=3H^2$, and $h(M_n,\Sigma_0)\ge n$.
\end{theorem}

\begin{proof}
With $\eta=-e^{-Ht}/H$ the metric is conformal to $-d\eta^2+dx^2+dy^2+dz^2$ with $\eta_+=0$, so
$\Sigma_0$ has optical radius $R=1/H=\frac{L_n}{2}-\frac{3L_n}{4n}$. Place sources at
$p_i=(iL_n/n,0,0)$ and let $q_i=p_i+(L_n/2,0,0)$. Omitting $p_j$, the point $q_j$ is at distance
at most $\frac{L_n}2-\frac{L_n}n<R$ from every other source. For any point, some $q_i$ is within
$x$-distance $\frac{L_n}{2n}$, so its distance to $p_i$ is at least
$\frac{L_n}2-\frac{L_n}{2n}>R$. Thus the $n$ sources are minimally infeasible.
\end{proof}

No bound depending only on dimension therefore holds for locally de Sitter vacua with compact
spatial slices; the obstruction comes from the topology of the slice.

\section{A vacuum universe that keeps switching}\label{sec:kasner}

In the examples so far the causal Helly number of a slice is governed by a finite conformal time,
and once a model has entered its final phase it stays there. We now show that this is not forced,
even in vacuum. We fix one spacetime and one rule for the experiment, and the answer switches
between $4$ and $\infty$ forever.

\paragraph{Experiments of fixed duration.}
Let $t$ be a time function on $M$ and $\Delta>0$. Write $M^{<T}=\{t<T\}$, an open subset of $M$
and so a spacetime in its own right. For the slice $\Sigma_{t_0}=\{t=t_0\}$ put
\[
h_\Delta(M,\Sigma_{t_0})=h\bigl(M^{<t_0+\Delta},\Sigma_{t_0}\bigr).
\]
This is the causal Helly number of \cref{def:helly} when a common receiver must be reached before
time $t_0+\Delta$. When $t$ is proper time along a family of comoving observers, every experiment
grants these observers the same proper waiting time $\Delta$.

\paragraph{The Kasner torus.}
Fix a unit vector $n\in\R^3$, write $v_\parallel=(v\cdot n)n$ and $v_\perp=v-v_\parallel$, and on
$(0,\infty)\times\R^3$ consider
\begin{equation}\label{eq:kasner}
G=-dt^2+t^{-2/3}(dx\cdot n)^2+t^{4/3}\bigl(|dx|^2-(dx\cdot n)^2\bigr).
\end{equation}
In linear coordinates with respect to an orthonormal basis of $\R^3$ whose first vector is $n$,
this is the Kasner metric~\cite{Kasner21} with exponents $(-\frac13,\frac23,\frac23)$. Their sum and the sum of their squares are both $1$, so $G$ is
Ricci-flat, and since the exponents are not a permutation of $(1,0,0)$ it is not flat (its
Kretschmann scalar is $64/(27t^4)$). Spatial translations are
isometries, so $G$ descends to the Kasner torus
\[
M_n=(0,\infty)\times X,\qquad X=\R^3/\Lambda,\qquad \Lambda=2\Z^3 .
\]
It is a vacuum solution of the Einstein equations with vanishing cosmological constant on a fixed compact
space, with no matter and fixed Kasner exponents, lattice and axis orientation. The comoving curves $x=\text{const}$
are geodesics parametrised by proper time $t$, so $h_1(M_n,\Sigma_t)$ is the Helly number of
experiments in which every comoving observer waits one unit of proper time.

\paragraph{Reach bodies.}
For the rest of this section let $G=-dt^2+dx^{\mathsf T}A(t)\,dx$ on $I\times\R^3$, with $A$
smooth and positive definite, and let $\pi:\R^3\to X$ be the projection. For $t_0<u$ in $I$ put
\[
E_u=\{w:\ w^{\mathsf T}A(u)w\le1\},\qquad
K_{t_0,u}=\Bigl\{\int_{t_0}^{u}w(r)\,dr:\ w \text{ measurable},\ w(r)\in E_r\Bigr\}.
\]

\begin{lemma}\label{lem:reach}
\begin{enumerate}
\item[(a)] $(t_0,x)$ causally precedes $(u,y)$ in $(I\times\R^3,G)$ if and only if $y-x\in K_{t_0,u}$.
$K_{t_0,u}$ is a centrally symmetric convex body with support function
$h_{t_0,u}(\xi)=\int_{t_0}^u\bigl(\xi^{\mathsf T}A(r)^{-1}\xi\bigr)^{1/2}dr$.
\item[(b)] $K_{t_0,u}$ is strictly convex and its boundary is of class $C^1$; in particular its
gauge $F$ is convex, even, and $C^1$ on $\R^3\setminus\{0\}$.
\item[(c)] $\bigcup_{t_0<u<T}K_{t_0,u}=\operatorname{int}K_{t_0,T}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Since $dt$ is timelike, a future causal curve can be parametrised by $t$ as
$r\mapsto(r,x(r))$ with $x$ Lipschitz and $\dot x(r)\in E_r$ almost everywhere, and every such
curve is causal~\cite[pp.~184, 215]{HawkingEllis}. So the reachable displacements are the integrals
$\int_{t_0}^uw$ of measurable selections $w(r)\in E_r$, and $K_{t_0,u}$ is the set of these integrals.
It is convex because the selections form a convex set, and compact by~\cite{Aumann65} (or as the
image of the weakly compact convex set of selections in $L^2$ under a continuous linear map).
For every selection, $\langle\xi,\int w\rangle\le\int(\xi^{\mathsf T}A(r)^{-1}\xi)^{1/2}dr$, and
the continuous selection
\[
w_\xi(r)=A(r)^{-1}\xi\big/(\xi^{\mathsf T}A(r)^{-1}\xi)^{1/2}
\]
attains equality; this is the support formula. Each $E_r$ is symmetric, hence so is $K_{t_0,u}$,
and it contains a ball, so it is a convex body. Finally, every point of $K_{t_0,u}$ is reached by a
smooth causal curve: by (b), whose proof uses only the support formula, each support set of
$K_{t_0,u}$ is a single point, so each boundary point is $\int w_\xi$ for some $\xi\ne0$, and every
point is $\mu\int w_\xi$ with $0\le\mu\le1$, the integral of the smooth selection $\mu w_\xi$.

(b) For $B$ positive definite, the Hessian of $\xi\mapsto(\xi^{\mathsf T}B\xi)^{1/2}$ is
$\bigl((\xi^{\mathsf T}B\xi)B-B\xi\xi^{\mathsf T}B\bigr)/(\xi^{\mathsf T}B\xi)^{3/2}$, which by
Cauchy--Schwarz for the inner product $B$ is positive semidefinite with kernel spanned by $\xi$.
Integrating, $h_{t_0,u}$ is smooth on $\R^3\setminus\{0\}$ with Hessian positive definite on
$\xi^\perp$. Hence $K_{t_0,u}$ is of class $C^2_+$~\cite[\S2.5]{Schneider14}: its boundary is a
$C^2$ surface with positive Gauss curvature, so it is strictly convex and $C^1$.

(c) Let $0<c\le C$ bound the semi-axes of $E_r$ for $r\in[t_0,T]$. Concatenating selections gives
$K_{t_0,u}+c(T-u)\bar B\subseteq K_{t_0,T}\subseteq K_{t_0,u}+C(T-u)\bar B$ for $t_0<u<T$, where
$\bar B$ is the closed unit ball. The first inclusion shows that $K_{t_0,u}\subseteq
\operatorname{int}K_{t_0,T}$. Conversely let $x\in\operatorname{int}K_{t_0,T}$, so $x=\mu y$ with
$y\in K_{t_0,T}$ and $0\le\mu<1$. Choose $u<T$ with $\mu C(T-u)\le(1-\mu)c(u-t_0)$. Since
$K_{t_0,u}\supseteq c(u-t_0)\bar B$,
\[
x\in\mu K_{t_0,u}+\mu C(T-u)\bar B\subseteq\mu K_{t_0,u}+(1-\mu)K_{t_0,u}=K_{t_0,u}. \qedhere
\]
\end{proof}

\begin{proposition}\label{prop:torus-reduction}
Let $O=\operatorname{int}K_{t_0,t_0+\Delta}$. Finitely many events $(t_0,\pi(x))$, $x\in P$, have a
common future in $M^{<t_0+\Delta}$ if and only if $\bigcap_{x\in P}\pi(x+O)\ne\emptyset$. Hence
$h_\Delta(I\times X,\Sigma_{t_0})=H\bigl(\{\pi(x+O):x\in\R^3\}\bigr)$.
\end{proposition}

\begin{proof}
Causal curves in the quotient lift to the cover, so by \cref{lem:reach}(a) the future of
$(t_0,\pi(x))$ inside $M^{<t_0+\Delta}$ consists of the events $(u,\pi(x+v))$ with $t_0\le u<t_0+\Delta$
and $v\in K_{t_0,u}$, with $K_{t_0,t_0}=\{0\}$. By \cref{lem:reach}(c) its projection to $X$ is $\pi(x+O)$. A common future
event projects to a common point. Conversely, if $y$ is a common point then for each $x\in P$ some
$u_x<t_0+\Delta$ works, and since $K_{t_0,u}$ increases with $u$ the event
$(\max_x u_x,y)$ is a common future event.
\end{proof}

So $h_\Delta$ is again a Helly number of translates, now of the projected open convex body
$\pi(O)$ on a flat torus. Write $F$ for the gauge of $K=\bar O$, so $O=\{F<1\}$, and recall that
$y\in\pi(c+O)$ iff $F(y-c-\mu)<1$ for some $\mu\in\Lambda$. For $c,x\in\R^3$ we say that the source
$c$ \emph{reaches} $x$ if $\pi(x)\in\pi(c+O)$, and that it \emph{misses} $x$ otherwise. The next two lemmas decide the two
phases that we need. In both, $K\subset\R^3$ is a centrally symmetric, strictly convex body with
$C^1$ boundary and $O$ is its interior.

\begin{lemma}[exact four]\label{lem:four}
If $6K\cap(\Lambda\setminus\{0\})=\emptyset$ then $H(\{\pi(x+O)\})=4$.
\end{lemma}

\begin{proof}
\emph{Upper bound.} Let $P$ be finite with every subfamily of at most four members feasible. If $P$ is empty there is nothing to prove. Fix
$x_0\in P$ and a lift $\hat x_0$. For $x\in P$ the pair $\{x_0,x\}$ is feasible, so some lift
$\hat x$ satisfies $\hat x-\hat x_0\in O-O=2O$. It is unique, since two such lifts differ by a
period in $4O$. If $Q\subseteq P$ is feasible, pick $x_1\in Q$ and a common point, lifted to $y$
with $y-\hat x_1\in O$. For $x\in Q$ let $\mu_x$ be a period with $y-\hat x-\mu_x\in O$. Then
\[
\mu_x=(y-\hat x_1)-(y-\hat x-\mu_x)-(\hat x-\hat x_0)+(\hat x_1-\hat x_0)\in 2O+4O=6O,
\]
so $\mu_x=0$. Thus the Euclidean convex sets $\hat x+O$, $x\in P$, meet four at a time, and by
Helly's theorem in $\R^3$~\cite{Helly23} they have a common point, whose projection is common to
the $\pi(x+O)$.

\emph{Lower bound.} Let $u_1,\dots,u_4$ be unit vectors with $\sum u_i=0$ (the vertices of a
regular tetrahedron), let $q_i\in\partial K$ be the support point of $K$ in direction $u_i$, and
for small $\varepsilon>0$ put $c_i=-q_i-\varepsilon u_i$. A common point of all four sets lifts
to $y$ with $y-c_i-\mu_i\in O$. As in the upper bound, $\mu_i-\mu_j\in2O+2K+2\varepsilon\bar B$,
which contains no nonzero period for small $\varepsilon$, so we may take all $\mu_i=0$. Then
$\langle u_i,y-c_i\rangle<\langle u_i,q_i\rangle$, that is $\langle u_i,y\rangle<-\varepsilon$, and
summing over $i$ gives $0<-4\varepsilon$. So the family is infeasible. If $j$ is omitted, the
other three $u_i$ are linearly independent, so there is $w$ with $\langle u_i,w\rangle=-2$ for
$i\ne j$. Then $\varepsilon w-c_i=q_i+\varepsilon(w+u_i)$ with $\langle u_i,w+u_i\rangle=-1<0$.
Since $\partial K$ is $C^1$ at $q_i$ with outer normal $u_i$, this point lies in $O$ for small
$\varepsilon$. So every three of the sets meet, and $H\ge4$.
\end{proof}

\begin{lemma}[one period inside the double body]\label{lem:two-sheet}
Suppose $K+\Lambda\ne\R^3$ and there is $\lambda\in\Lambda$ with $1<F(\lambda)<2$ and $F(\mu)>2$
for all $\mu\in\Lambda\setminus\{0,\pm\lambda\}$. Then $H(\{\pi(x+O)\})=\infty$.
\end{lemma}

\begin{proof}
The idea is that near the crease $\partial K\cap\partial(K+\lambda)$ the set received from a source
is the complement of a thin wedge, and translates of a wedge can cover a region in a way that no
small subfamily does. We fix constants depending only on $K$ and $\Lambda$, then a finite family of guards $\mathcal G$
and $\sigma_1>0$, and then, for each small $\delta>0$, a family of labels $\mathcal L_\delta$. The family
$\mathcal G\cup\mathcal L_\delta$ is infeasible, and every subfamily with fewer than
$\sigma_1/(C_1\delta)$ labels is feasible, where $C_1$ does not depend on $\delta$. So a minimally
infeasible subfamily has at least $\sigma_1/(C_1\delta)$ members, and $H=\infty$.

\emph{The crease.} Since $F(\lambda)<2$, the point $\lambda/2$ lies in $O\cap(O+\lambda)$. The
boundary of the convex body $K\cap(K+\lambda)$ is connected and is the union of its parts on
$\partial K$ and on $\partial K+\lambda$, both nonempty because $K\ne K+\lambda$; so
$\partial K$ and $\partial K+\lambda$ meet. Let $x_*$ be a common point, so
$F(x_*)=F(x_*-\lambda)=1$. Put $e=\lambda/|\lambda|$, $g_1=\nabla F(x_*)$, $g_2=\nabla F(x_*-\lambda)$,
$a_1=\langle g_1,e\rangle$ and $a_2=\langle g_2,e\rangle$. Along the chord $\phi(r)=F(x_*-re)$,
$0\le r\le|\lambda|$, we have $\phi=1$ at both ends and $\phi<1$ inside by strict convexity, so
the convex function $\phi$ has $\phi'(0)<0<\phi'(|\lambda|)$; that is, $a_1>0>a_2$. The vectors
$g_1$ and $g_2$ are not negatively proportional: otherwise the outer normals of $K$ at $x_*-\lambda$
and at $-x_*$ would agree, strict convexity would give $x_*-\lambda=-x_*$, and $F(\lambda)=2F(x_*)=2$.
So $v=g_1/|g_1|+g_2/|g_2|$ has $\gamma=\min(\langle g_1,v\rangle,\langle g_2,v\rangle)>0$.
The remaining periods are far: for $\mu\notin\{0,\lambda\}$,
\[
F(x_*-\mu)\ge1+\eta_0,\qquad \eta_0=\min\Bigl(2F(\lambda)-2,\ \min_{\mu\ne0,\pm\lambda}F(\mu)-2\Bigr)>0,
\]
using $F(x_*+\lambda)\ge F(2\lambda)-F(\lambda-x_*)=2F(\lambda)-1$ and $F(x_*-\mu)\ge F(\mu)-1$ (the
minimum exists because $F$ is a norm and $\Lambda$ is discrete). By symmetry the same holds at $-x_*$
with $\lambda$ replaced by $-\lambda$. Finally $F$ is Lipschitz, $|F(a)-F(b)|\le|a-b|/\rho$, where
$\rho$ is the inradius of $K$.

\emph{Labels.} Fix $\kappa\ge\max(a_1,|a_2|)/\gamma$. For $h\in\R$ put
\[
c_h=he-x_*-\kappa\delta v,\qquad c_h'=he+x_*+\kappa\delta v .
\]
Write receivers near the line $\R e$ as $x=se+z$ with $z\perp e$, and put $w=(s-h)e+z$. Then
$x-c_h=x_*+w+\kappa\delta v$ and $x-c_h-\lambda=x_*-\lambda+w+\kappa\delta v$, while
$x-c'_h=-(x_*+\kappa\delta v-w)$ and $x-c_h'+\lambda=-(x_*-\lambda+\kappa\delta v-w)$.

\emph{The labels exclude a tube.} Choose the ideal foot
$h^*(x)=s-\langle g_2-g_1,z\rangle/(a_1-a_2)$, for which $\langle g_1,w\rangle=\langle g_2,w\rangle=:V^*$.
If $|h-h^*|\le\delta$ then $\langle g_i,w\rangle\ge V^*-\delta\max(a_1,|a_2|)$ and
$\langle g_i,-w\rangle\ge-V^*-\delta\max(a_1,|a_2|)$. Suppose $V^*\ge0$. By convexity of $F$,
\[
F(x_*+w+\kappa\delta v)\ge1+\langle g_1,w\rangle+\kappa\delta\langle g_1,v\rangle\ge1,\qquad
F(x_*-\lambda+w+\kappa\delta v)\ge1+\langle g_2,w\rangle+\kappa\delta\langle g_2,v\rangle\ge1,
\]
and if $|w|+\kappa\delta|v|<\rho\eta_0$ all other translates give $F>1$. So $c_h$ does not reach $x$.
If $V^*\le0$ the same computation with $-w$ shows that $c'_h$ does not reach $x$. Now fix
$\sigma_0,r_\perp>0$ small and let
$N=\{se+z:\ |s|\le\sigma_0,\ z\perp e,\ |z|\le r_\perp\}$, so that $|h^*(x)-s|\le C_0r_\perp$ on
$N$ with $C_0=|g_2-g_1|/(a_1-a_2)$. Let $\mathcal L_\delta$ consist of $c_h$ and $c'_h$ for
$h\in\delta\Z\cap[-\sigma_0-C_0r_\perp-\delta,\ \sigma_0+C_0r_\perp+\delta]$, and take
$\sigma_0+C_0r_\perp\le|\lambda|/4$. For $x\in N$ some $h$ in this range has $|h-h^*(x)|\le\delta$,
and for it $|w|\le|s-h^*(x)|+\delta+|z|\le(1+C_0)r_\perp+\delta$. So every point of $N$ is missed by
some label as soon as
\[
(1+C_0)r_\perp+\delta(1+\kappa|v|)<\rho\eta_0 ,
\]
which holds for $r_\perp$ and $\delta$ small, whatever $\sigma_0$ is.

\emph{Guards.} We claim that for each $y\notin\Lambda$ there is a source $p$ with
$0\in p+O+\Lambda$ and $y\notin p+K+\Lambda$. Otherwise $O+\Lambda\subseteq K+\Lambda+y$, so
$\pi(O)\subseteq A+y$ for the compact set $A=\pi(K)$, and taking closures $A\subseteq A+y$, since
$A=\pi(\bar O)\subseteq\overline{\pi(O)}$. The set $(A+y)\setminus A$ is relatively open in $A+y$
because $A$ is closed, and it has measure zero because $A\subseteq A+y$ and the two sets have the
same finite volume. As $\pi$ is open, $\pi(O)\subseteq\operatorname{int}A$, so $A+y$ is the closure
of its interior and every nonempty relatively open subset of it has positive measure. Hence
$(A+y)\setminus A$ is empty and $A=A+y$.

Now take $u\notin K+\Lambda$ whose $F$-nearest period is unique, and translate so that this period
is $0$. Such $u$ exist: if $F(u-\mu)=F(u-\mu')$ on an open set then the gradients agree there, so
$u-\mu$ and $u-\mu'$ have the same gauge and the same outer normal, and strict convexity gives
$\mu=\mu'$; and near any point only finitely many periods can be nearest, so the points with two
nearest periods form a set with empty interior, which cannot contain the nonempty open set
$\R^3\setminus(K+\Lambda)$. Put $r=F(u)>1$ and $b=u/r\in\partial K$. For $\mu\ne0$,
$F(b-\mu)\ge F(u-\mu)-(r-1)>1$, so on a neighbourhood $U$ of $b$ the set $K+\Lambda$ coincides with
$K$. Since $b\in K+\Lambda=K+\Lambda+y$, some translate $K'=K+\tau$ with $\tau\in\Lambda+y$
contains $b$, and $K'\cap U\subseteq K$; in particular $b\notin\operatorname{int}K'$. Let $H$ be a
supporting half-space of $K$ at $b$. It contains $K'\cap U$, and for $z\in K'$ the segment from $b$
to $z$ lies in $K'$ and starts in $U\cap H$ with $b\in\partial H$, so $z\in H$. Thus $b-\tau$
maximises the same linear functional on $K$ as $b$ does, and since $K$ is strictly convex,
$b-\tau=b$. So $\tau=0$ and $y\in\Lambda$, a contradiction.

Each such guard misses a neighbourhood of $y$ (as $p+K+\Lambda$ is closed) and reaches a
neighbourhood of $0$. By compactness finitely many guards $\mathcal G$ miss every point of
$X\setminus\pi(\operatorname{int}N)$, and there is $\sigma_1\in(0,\sigma_0)$ such that every guard
reaches the segment $S=\pi(\{se:|s|\le\sigma_1\})$.

\emph{Conclusion.} The family $\mathcal G\cup\mathcal L_\delta$ is infeasible: labels miss $N$ and
guards miss its complement. Now take $x=se\in S$ and a label $c_h$, with $r=s-h$. Taking also
$\delta\le|\lambda|/4-\sigma_1$, we have $|r|\le\sigma_1+|\lambda|/4+\delta\le|\lambda|/2$. The points $x_*+re$ with $-|\lambda|<r<0$ and $x_*-\lambda+re$ with
$0<r<|\lambda|$ lie on the open chord between $x_*-\lambda$ and $x_*$, inside $O$. By
differentiability at $x_*$ and $x_*-\lambda$ there are $r_0,\eta_1>0$ with $F(x_*+re)\le1+a_1r/2$ for
$-r_0\le r\le0$, $F(x_*-\lambda+re)\le1+a_2r/2$ for $0\le r\le r_0$, and both values at most
$1-\eta_1$ for $r_0\le|r|\le|\lambda|/2$ on the respective sides. Adding the Lipschitz error
$\kappa\delta|v|/\rho$, the label $c_h$ reaches $x$ unless $|r|\le C_1\delta$, with
$C_1=4\kappa|v|/(\rho\min(a_1,|a_2|))$, for small $\delta$. The same holds for $c'_h$. So each label
misses a part of $S$ of length at most $2C_1\delta$, while guards miss none of it. A subfamily
containing fewer than $\sigma_1/(C_1\delta)$ labels therefore has a common point on $S$. (The
constants $r_0,\eta_1,C_1$ depend only on $F$, $\lambda$ and $\kappa$, and $\mathcal G$ and $\sigma_1$ are
fixed before $\delta$.)
\end{proof}

\paragraph{The optical body of one unit of proper time.}
For the Kasner metric~\eqref{eq:kasner}, $A(u)=u^{-2/3}nn^{\mathsf T}+u^{4/3}(I-nn^{\mathsf T})$.
Write $K_t=K_{t,t+1}$, $s=t^{1/3}$, $\sigma=(1+1/t)^{2/3}$, and
\[
\mathcal E_s=\{v:\ F_s(v)\le1\},\qquad F_s(v)^2=\frac{|v_\parallel|^2}{s^2}+s^4|v_\perp|^2 ,
\]
an ellipsoid with semi-axis $s$ along $n$ and $s^{-2}$ across.

\begin{lemma}\label{lem:sandwich}
$\sigma^{-1}\mathcal E_s\subseteq K_t\subseteq\sigma\mathcal E_s$, so the gauge of $K_t$ lies between
$\sigma^{-1}F_s$ and $\sigma F_s$. The volume of $K_t$ is at most $\frac{4\pi}3\sigma^3s^{-3}$.
\end{lemma}

\begin{proof}
For $u\in[t,t+1]$ the ellipsoid $E_u$ has semi-axes $u^{1/3}\in[s,(1+1/t)^{1/3}s]$ along $n$ and
$u^{-2/3}\in[(1+1/t)^{-2/3}s^{-2},s^{-2}]$ across, so $\sigma^{-1}\mathcal E_s\subseteq E_u\subseteq
\sigma\mathcal E_s$. Integrating selections over an interval of length one gives the same
inclusions for $K_t$.
\end{proof}

Since only the lattice points in small multiples of $K_t$ matter, the relevant quantities for $k\in\Z^3$ are its length
along $n$ and its distance $\mathrm{d}(k)=|k_\perp|$ from the line $\R n$. We use the elementary
bound
\begin{equation}\label{eq:cross}
|k\times k'|\le|k|\,\mathrm d(k')+|k'|\,\mathrm d(k)\qquad(k,k'\in\R^3),
\end{equation}
which follows from $k\times k'=(k'\cdot n)(k\times n)+k\times k'_\perp$ and $|k\times n|=\mathrm d(k)$.
For $k,k'\in\Z^3$ not parallel, $k\times k'$ is a nonzero integer vector, so the left side is at
least $1$.

\begin{theorem}\label{thm:kasner}
Let $\alpha=\sum_{i\ge1}10^{-i!}$ and $n=(1,\alpha,0)/\sqrt{1+\alpha^2}$. For $j\ge3$ put
$q_j=10^{j!}$, $k_j=(q_j,\ q_j\sum_{i\le j}10^{-i!},\ 0)\in\Z^3$ and $a_j=|k_j\cdot n|$, and let
\[
I_j=\bigl\{t:\ a_j/0.65<t^{1/3}<a_j/0.55\bigr\},\qquad
I'_j=\bigl\{t:\ 8q_j^{j/2}\le t^{1/3}\le q_j^{j}/48\bigr\}.
\]
Then $I_3<I'_3<I_4<I'_4<\cdots$, and on the Kasner torus $M_n$
\[
h_1(M_n,\Sigma_t)=\infty\ \ (t\in I_j),\qquad h_1(M_n,\Sigma_t)=4\ \ (t\in I'_j).
\]
So in one fixed vacuum universe, experiments that all last one unit of proper time switch between
exact Helly number $4$ and infinite Helly number infinitely often.
\end{theorem}

\begin{proof}
\emph{Arithmetic.} Write $q=q_j$. The second coordinate of $k_j$ is
$p_j=\sum_{i\le j}10^{j!-i!}\equiv1\pmod{10}$, so $k_j$ is primitive. The tail
$\alpha-p_j/q=\sum_{i>j}10^{-i!}$ lies between $q^{-j-1}$ and $2q^{-j-1}$, since
$10^{-(j+1)!}=q^{-j-1}$. As $k_j\times n=(0,0,q\alpha-p_j)/\sqrt{1+\alpha^2}$ and $0<\alpha<1$,
\[
\beta_j:=\mathrm d(k_j)\in\bigl(q^{-j}/\sqrt2,\ 2q^{-j}\bigr),\qquad q\le|k_j|<\sqrt2\,q,\qquad
a_j=\bigl(|k_j|^2-\beta_j^2\bigr)^{1/2}>0.99\,q .
\]
All times considered have $t\ge10^{18}$, so $\sigma<1+10^{-17}$ and we use $\sigma<1.01$ freely.

\emph{Infinite phase.} Let $t\in I_j$, so $1.5q<s<2.6q$. Then
$F_s(k_j)^2=a_j^2/s^2+\beta_j^2s^4$ with $a_j/s\in(0.55,0.65)$ and
$\beta_j^2s^4<4q^{-2j}(2.6q)^4<10^{-9}$, so $0.55<F_s(k_j)<0.651$. By \cref{lem:sandwich} the
period $\lambda=2k_j$ has $1.08<F(\lambda)<1.32$ for the gauge $F$ of $K_t$. Let $k'\in\Z^3\setminus\{0,\pm k_j\}$ with
$F(k')\le1$, so $F_s(k')\le1.01$: then $|k'_\parallel|\le1.01s$ and $\mathrm d(k')\le1.01s^{-2}$.
If $k'=mk_j$ then $|m|\ge2$ and $F_s(k')\ge1.1$, which is impossible. Otherwise
by~\eqref{eq:cross}
\[
1\le|k_j|\,\mathrm d(k')+|k'|\,\beta_j<\sqrt2\,q\cdot\frac{1.01}{2.25q^2}+2.7q\cdot2q^{-j}<1,
\]
a contradiction. Hence every period $\mu=2k'\ne0,\pm\lambda$ has $F(\mu)=2F(k')>2$. The volume of
$K_t$ is less than $\frac{4\pi}{3}\cdot1.01^3s^{-3}<8=\operatorname{vol}X$, and
$\operatorname{vol}\pi(K_t)\le\operatorname{vol}K_t$, so $K_t+\Lambda\ne\R^3$.
By \cref{lem:reach}(b) and \cref{lem:two-sheet,prop:torus-reduction}, $h_1(M_n,\Sigma_t)=\infty$.

\emph{Exact four.} Let $t\in I'_j$ and suppose $k'\in\Z^3\setminus\{0\}$ has $F(k')\le3$. Using the stronger estimate $\sigma<1+10^{-17}$ above,
$F_s(k')\le3\sigma<3.01$, so $|k'|\le3.02s$ and $\mathrm d(k')\le3.01s^{-2}\le3.01/(64q^j)$. If
$k'=mk_j$ then $\mathrm d(k')=|m|\beta_j\ge\beta_j>q^{-j}/\sqrt2$, which is impossible.
Otherwise
\[
1\le|k_j|\,\mathrm d(k')+|k'|\,\beta_j<\sqrt2\,q\cdot\frac{3.01}{64q^{j}}+3.02\cdot\frac{q^j}{48}\cdot2q^{-j}<0.2,
\]
a contradiction. So $3K_t\cap\Z^3=\{0\}$, that is $6K_t\cap\Lambda=\{0\}$, and
$h_1(M_n,\Sigma_t)=4$ by \cref{lem:four,prop:torus-reduction}.

\emph{Order.} $\sup_{t\in I_j}t^{1/3}<2.6q_j<8q_j^{j/2}$, and
$q_j^j/48<0.99\,q_{j+1}/0.65<\inf_{t\in I_{j+1}}t^{1/3}$ because $q_{j+1}=q_j^{j+1}$. Each
$I'_j$ is nonempty since $q_j^{j/2}\ge10^9>384$, so $8q_j^{j/2}<q_j^j/48$.
\end{proof}

The orientation in \cref{thm:kasner} is special: the switching is driven by the unusually good
rational approximations $k_j$ to the line $\R n$. For a typical orientation the experiments
settle.

\begin{proposition}\label{prop:kasner-typical}
For almost every unit vector $n$ there is $t_n$ with $h_1(M_n,\Sigma_t)=4$ for all $t\ge t_n$.
\end{proposition}

\begin{proof}
Let $t\ge1000$, so $\sigma<1.001$, and let $k\in\Z^3\setminus\{0\}$ with $F(k)\le3$ for the gauge
of $K_t$. As above,
$\mathrm d(k)\le3.01s^{-2}$ and $|k|\le3.02s+1\le4s$, so the angle $\theta$ between $k$ and the
line $\R n$ satisfies $\sin\theta=\mathrm d(k)/|k|\le50|k|^{-3}$. The set of unit vectors $n$
within this angle of $\pm k$ is a pair of closed caps, hence measurable, with area at most
$C|k|^{-6}$ (for the finitely many $k$ with $50|k|^{-3}>1$ use the bound $4\pi$), and
$\sum_{k\ne0}|k|^{-6}<\infty$. By
the Borel--Cantelli lemma, for almost every $n$ only finitely many $k$ satisfy
$\mathrm d(k)\le50|k|^{-2}$; discarding a null set we may also assume that $n$ is parallel to no
integer vector. Each of these finitely many $k$ has $\mathrm d(k)>0$, so
$\mathrm d(k)>3.01s^{-2}$ for all large $t$. Then $3K_t\cap\Z^3=\{0\}$, and \cref{lem:four,prop:torus-reduction} give
$h_1(M_n,\Sigma_t)=4$.
\end{proof}

\begin{remark}\label{rem:kasner}
The mechanism is a moving lattice test. Over one unit of proper time the reach body $K_t$ is a
needle of length about $2t^{1/3}$ along $n$ and width about $2t^{-2/3}$ across it. Whether a
half-period lies inside $K_t$ is a question about how well $n$ is approximated by integer
directions at scale $t^{1/3}$, and Kasner expansion sweeps through all scales. The analytic
inputs (the Kasner solution~\cite{Kasner21}, Liouville-type approximation and the Borel--Cantelli
lemma) are classical. \Cref{prop:torus-reduction} plays the role that the conformal reduction of
\cref{sec:def} plays for de Sitter space.
\end{remark}

\section{Squashed Hopf fibres}\label{sec:berger}

How robust is the value $5$ on the central slice? We deform the round $\Sph^3$ by rescaling its
Hopf fibres, and show that a moderate squashing makes the central value infinite. Identify $\Sph^3$ with the unit sphere of $\C^2$, write $\ip{p}{q}$ for the Hermitian
product (conjugate-linear in $p$), and let $\alpha_p(v)=\mathrm{Re}\ip{ip}{v}$. For $\tau>0$ the
\emph{Berger metric} is
\[
g_\tau(v,v)=|v|^2+(\tau^2-1)\alpha_p(v)^2 .
\]
It is $U(2)$-invariant, round for $\tau=1$, and the Hopf circles $\{e^{i\theta}p\}$ have length
$2\pi\tau$. Consider the conformally ultrastatic model
$M_\tau=(-\frac\pi2,\frac\pi2)\times\Sph^3$, $g=\cos^{-2}\eta\,(-d\eta^2+g_\tau)$, whose central slice
$\eta=0$ has optical radius $\pi/2$. For $\tau=1$ it is global de Sitter. For $\tau\ne1$ it is a
geometric toy model of an anisotropic slice; we make no claim that it solves Einstein's equations
with standard matter.

Write $d_\tau$ for the distance of $g_\tau$ and $H_\tau(R)$ for its equal-ball Helly number.
Since $U(2)$ acts transitively on pairs with a given Hermitian product,
$d_\tau(p,q)=D_\tau(\ip pq)$ for a function $D_\tau$ on the closed unit disc.

\begin{lemma}\label{lem:berger}
Let $0<\tau<1$. Then
\begin{enumerate}
\item[(a)] $\tau\arccos\mathrm{Re}\,z\le D_\tau(z)\le\arccos\mathrm{Re}\,z$;
\item[(b)] $D_\tau(i\eta)\le\frac\pi2\sqrt{1-(1-\tau^2)\eta^2}$ for real $\eta\in[-1,1]$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $\alpha_p(v)^2\le|v|^2$ gives $\tau^2|v|^2\le g_\tau(v,v)\le|v|^2$, and the round distance is
$\arccos\mathrm{Re}\ip pq$. (b) If $\ip pq=i\eta$ then $\mathrm{Re}\ip pq=0$ and
$\gamma(s)=\cos s\,p+\sin s\,q$, $0\le s\le\pi/2$, is a unit-speed round geodesic from $p$ to
$q$. Along it $\alpha_{\gamma}(\gamma')=\mathrm{Re}\ip{i\gamma}{\gamma'}=\mathrm{Re}\ip{ip}{q}=\eta$
is constant, so its $g_\tau$-length is $\frac\pi2\sqrt{1+(\tau^2-1)\eta^2}$.
\end{proof}

\paragraph{Geodesics of moderately squashed spheres.}
From now on let $\frac1{\sqrt2}\le\tau\le1$ and put $a=\tau^{-2}-1\in[0,1]$. The inverse metric
of $g_\tau$ is $|\xi|^2+a\,\xi(iq)^2$ at $q$, where $|\xi|$ is the round norm and $\xi(iq)$ is the
momentum of the Hopf action $q\mapsto e^{i\psi}q$. Since this action is by round isometries,
the two terms Poisson-commute. For related cut-locus and diameter results for Berger
metrics, see~\cite{Pod18,Pod26}. In our normalization the geodesic flow of $g_\tau$ is the round geodesic flow
followed by a Hopf rotation, each run at a constant rate. Explicitly, fix $p$, let
$k\in[-1,1]$, let $e$ be a unit vector with $\ip pe=0$, and put
\[
v=ikp+\sqrt{1-k^2}\,e,\qquad h=\sqrt{1+ak^2},\qquad s=\frac th,\qquad \beta=\frac{akt}h .
\]
Every unit-speed $g_\tau$-geodesic from $p$ is
\begin{equation}\label{eq:berger-geo}
\gamma(t)=e^{i\beta}\bigl(\cos s\,p+\sin s\,v\bigr),\qquad\text{so}\qquad
z(t):=\ip p{\gamma(t)}=e^{i\beta}(C+ikS),
\end{equation}
with $C=\cos s$, $S=\sin s$. Write $r=|z|$ and $\varphi=\arg z$, and set
$Q=(1-k^2)\,\partial_k\beta=(1-k^2)at/h^3\ge0$. Note $\partial_ks=-k\,\partial_k\beta$.

\begin{lemma}\label{lem:berger-geo}
Let $\frac1{\sqrt2}\le\tau\le1$.
\begin{enumerate}
\item[(a)] For $0<t\le\frac\pi2$ and $0<k<1$: $S+QC>0$ and $0<\varphi<\pi$. At fixed $t$ the
modulus $r$ increases strictly with $k\in[0,1]$, from $\cos t$ to $1$, and along a curve of
constant $r$ the phase satisfies
\begin{equation}\label{eq:phase-rate}
\frac{d\varphi}{dt}\Big|_{r}=\frac hk>0 .
\end{equation}
For $k<0$ the same holds with $\varphi$ replaced by $-\varphi$; for $k=0$, $z=\cos t\ge0$.
\item[(b)] Every geodesic from $p$ of length $t\le\frac\pi2$ is the unique minimizing geodesic to
its endpoint. If moreover $|k|<1$, its endpoint is not conjugate to $p$.
\item[(c)] For $0<R\le\frac\pi2$, in the coordinates $y=(re^{i\varphi},\sqrt{1-r^2}\,e^{i\theta})$
the ball $B(p,R)$ is, up to the null set $\{r=1\}$,
$\{\cos R<r<1,\ |\varphi|<\varphi_R(r)\}$ for a function $0<\varphi_R(r)<\pi$.
\item[(d)] If $\ip py=x$ is real, then $d_\tau(p,y)=\arccos x$ for $x\ge0$, and
$d_\tau(p,y)>\frac\pi2$ for $x<0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Since $h\ge1$, $s\le t\le\frac\pi2$, so $C\ge0$ and $S>0$, which gives $S+QC>0$. For $k>0$,
$\arg(C+ikS)\in(0,\frac\pi2]$ and $0\le\beta=akt/h\le kt<\frac\pi2$ because $a\le1\le h$; hence
$0<\varphi<\pi$. Differentiating $r^2=C^2+k^2S^2$ and $\varphi=\beta+\arg(C+ikS)$ gives
\[
r_k=\frac{kS(S+QC)}r,\quad r_t=-\frac{(1-k^2)SC}{rh},\quad
\varphi_k=\frac{C(S+QC)}{r^2},\quad \varphi_t=\frac{k/r^2+ak}{h},
\]
and $\varphi_t-\varphi_kr_t/r_k=\bigl(k^2+(1-k^2)C^2+ak^2r^2\bigr)/(kr^2h)=h/k$, using
$k^2+(1-k^2)C^2=r^2$. Conjugation $k\mapsto-k$ reverses $\varphi$.

(b) Let $y$ be the endpoint of a geodesic $(t,k,\theta)$ with $t\le\frac\pi2$, where
$\theta$ is the phase of $e$'s second coordinate. If $0<r(y)<1$ then $|k|<1$. The sign of
$\varphi(y)$ fixes the sign of $k$ (with $k=0$ iff $\varphi=0$). For $k>0$, by (a) each
$t\in(\arccos r,\frac\pi2]$ has exactly one $k$ with $r(t,k)=r$, and along this branch $\varphi$ increases
strictly, so $t$ and $k$ are determined by $y$. The second coordinate of $\gamma(t)$ is
$e^{i\beta}S\sqrt{1-k^2}\,e^{i\theta}$ with $S\sqrt{1-k^2}>0$, which fixes $\theta$. The value
$r=0$ forces $C=0$ and $k=0$, so $t=\frac\pi2$. The value $r=1$ forces $k=\pm1$ (the Hopf
fibre through $p$, with phase $\pm t/\tau$). So at most one geodesic of length $\le\frac\pi2$ ends
at $y$. A minimizing geodesic exists and is no longer, so it is this one. For nonconjugacy
it suffices that $(t,k,\theta)\mapsto\gamma(t)$ has invertible differential. For $0<r<1$
and $k\ne0$, the Jacobian of $(t,k)\mapsto(r,\varphi)$ equals $-r_k\,h/k\ne0$. For $k=0$ and
$t<\frac\pi2$, $r_k=\varphi_t=0$, $r_t=-\sin t$ and $\varphi_k=(S+QC)/C$, so it is again
nonzero. At $r=0$, use $z$ itself: $z_t=-1$ and $z_k=i$. In each case the azimuth direction is
independent.

(c) Points with $r<\cos R$ are not reached by time $R$, since $r\ge C\ge\cos t$. For
$\cos R<r<1$ the branch of (a) runs from time $\arccos r$ at phase $0$ to time $R$ at phase
$\varphi_R(r)\in(0,\pi)$, monotonically. By (b) every point on it is first reached at that
time, so $d(p,y)<R$ exactly when $|\varphi|<\varphi_R(r)$.

(d) For $x>0$ we have $r=x$ and $\varphi=0$, and $d(p,y)\le\arccos x<\frac\pi2$ by
\cref{lem:berger}(a), so (b) applies and gives $k=0$ and $t=\arccos x$. For $x=0$, $r=0$ is
reached only at $t=\frac\pi2$. For $x<0$ the phase is $\pi$. By (a) this is not reached by a
geodesic with $|k|<1$ and $t\le\frac\pi2$. With $k=\pm1$ it is reached only at
$t=\pi\tau\ge\pi/\sqrt2$.
\end{proof}

\begin{lemma}\label{lem:berger-hess}
Let $\frac1{\sqrt2}\le\tau\le1$ and $0<R\le\frac\pi2$. Let $p_0$, $e$ be orthonormal for
$\ip\cdot\cdot$ and put $y_0=\cos R\,p_0+\sin R\,e$, which is the endpoint of the geodesic with
$k=0$. Near $y_0$ the function $f=d_\tau(p_0,\cdot)$ is smooth with round gradient
$n_0=-\sin R\,p_0+\cos R\,e$. The unit vector $W=\sin R\,ip_0-\cos R\,ie$ is tangent to
$\{f=R\}$ and horizontal ($\alpha_{y_0}(W)=0$), and the round Hessian satisfies
\[
\mathrm{Hess}\,f(W,W)=\frac{\sin2R+2aR\cos2R}{2\sin R\,(\sin R+aR\cos R)} .
\]
In particular $\mathrm{Hess}\,f(W,W)=-a\pi/2$ at $R=\frac\pi2$.
\end{lemma}

\begin{proof}
By \cref{lem:berger-geo}(b), $y_0$ is not a cut point of $p_0$, so $f$ is smooth near $y_0$ and
$\{f=R\}$ is the image of $(k,\theta)\mapsto\gamma(R)$. The covector $g_\tau(\gamma',\cdot)$ has
round norm $1/h$ and round direction $N=e^{i\beta}(-S\,p_0+C\,v)$, so the round gradient of $f$
is $N/h$. Put $E_1=i\sqrt{1-k^2}\,p_0-ke$ and $E_2=ie$, orthonormal tangents to the front. Direct
differentiation of \eqref{eq:berger-geo}, using $\partial_ks=-k\,\partial_k\beta$, gives
\[
\gamma_k-\beta_k\gamma_\theta=\frac{S+QC}{\sqrt{1-k^2}}E_1,\quad
N_k-\beta_kN_\theta=\frac{C-QS}{\sqrt{1-k^2}}E_1,\quad
\gamma_\theta=S\sqrt{1-k^2}\,E_2,\quad N_\theta=C\sqrt{1-k^2}\,E_2,
\]
up to the common factor $e^{i\beta}$. So the round shape operator of the front has eigenvalues
$\lambda_1=(C-QS)/(S+QC)$ on $E_1$ and $\lambda_2=C/S$ on $E_2$. On tangent vectors to the front,
$\mathrm{Hess}\,f=h^{-1}\times$ the shape form. At $k=0$ we have $h=1$, $s=R$, $Q=aR$,
$E_1=ip_0$ and $W=SE_1-CE_2$, so $\mathrm{Hess}\,f(W,W)=S^2\lambda_1+C^2\lambda_2$. Multiplying
by $S(S+QC)>0$ gives $S^3(C-QS)+C^3(S+QC)=SC-Q(S^2-C^2)=\frac12\sin2R+aR\cos2R$.
\end{proof}

\begin{theorem}\label{thm:berger-infinite}
Let $\frac1{\sqrt2}\le\tau<1$ and $a=\tau^{-2}-1$. Let $R_c\in(\frac\pi4,\frac\pi2)$ be the unique
root of $\tan2R+2aR=0$. Then $H_\tau(R)=\infty$ for every $R_c<R\le\frac\pi2$. In particular the
central slice of $M_\tau$, and every slice with $0\le\eta_0<\frac\pi2-R_c$, has causal Helly
number $\infty$.
\end{theorem}

On $(\frac\pi4,\frac\pi2)$ the function $\tan2R+2aR$ increases strictly from $-\infty$ to
$a\pi>0$, so $R_c$ exists and is unique. Since $\cos2R<0$ there, the numerator
$P(R)=\sin2R+2aR\cos2R$ of \cref{lem:berger-hess} is negative exactly for $R_c<R<\frac\pi2$.
At $R=\frac\pi2$ it equals $-a\pi<0$. Values of $R_c$ are in \cref{app:values}. As $\tau\to1$,
$R_c\to\frac\pi2$, consistent with the round value $5$ at $\tau=1$.

\begin{proof}
Fix $R\in(R_c,\frac\pi2]$ and write $d=d_\tau$ and $B(p)=B(p,R)$.

\emph{Step 1: a strictly concave contact.} Take $p_0$, $e$, $y_0$, $n_0$ and $W$ as in \cref{lem:berger-hess}.
Then $\mathrm{Hess}\,d(p_0,\cdot)(W,W)=-\mu<0$, and the pair $(p_0,y_0)$ is not a cut pair.

\emph{Step 2: global separation.} For every $y\ne y_0$ there is $p$ with $y_0\in B(p)$ and
$d(p,y)>R$. Let $v(p)=\int_{B(p)}q\,dq\in\R^4$ (round measure). It is equivariant under $U(2)$
and complex conjugation. The unitary stabilizer of $p$ fixes the complex line $\mathbb Cp$.
Conjugation in a unitary basis whose first vector is $p$ also fixes $p$ and reverses $ip$;
its invariance forces the component along $ip$ to vanish. Thus $v(p)=c_Rp$, with real $c_R$. By \cref{lem:berger-geo}(c), with round measure $r\,dr\,d\varphi\,d\theta$,
\[
c_R=\int_{B(p)}\mathrm{Re}\,z\;dq=2\pi\int_{\cos R}^1 2r^2\sin\varphi_R(r)\,dr>0.
\]
The sphere $\{d(p,\cdot)=R\}$ lies in the image of the $2$-sphere of unit initial vectors under
a smooth map, so it is null. If no $p$ separates $y$ from $y_0$, then $d(p,y_0)<R$ implies
$d(p,y)\le R$. By symmetry of $d$ this says $B(y_0)\subseteq\{d(y,\cdot)\le R\}$. Both sets have
the volume of $B(y_0)$, so $B(y_0)$ and $B(y)$ differ by a null set, and $c_Ry_0=c_Ry$. Hence
$y=y_0$.

\emph{Step 3: contacts with surrounding normals.} Let $\Pi\subset T_{y_0}\Sph^3$ be the round
orthogonal complement of $W$; it is spanned by $iy_0$ and $iW$ and contains $n_0$. The
antiunitary map $\kappa(z_1y_0+z_2W)=\bar z_1y_0+\bar z_2W$ is an isometry of $g_\tau$ and of the
round metric. It fixes $y_0$ and $W$ and acts as $-1$ on $\Pi$. So $\kappa p_0$ gives a contact at
$y_0$ with normal $-n_0$ and the same Hessian $-\mu$ along $W$. For $(y,n,t)$ near $(y_0,\pm n_0,R)$, with $n$ a round unit tangent at $y$, let $P(y,n,t)$ be the endpoint of the
unit-speed $g_\tau$-geodesic of length $t$ from $y$ whose covector is a negative multiple of the
round dual of $n$. By \cref{lem:berger-geo}(b) the cut time of the two reference geodesics exceeds $R$;
since the cut time is continuous on the unit tangent bundle, for $(y,n,t)$ near
$(y_0,\pm n_0,R)$ the geodesic is minimizing, $P$ is not a cut point of $y$, and $d$ is smooth
near $(P,y)$. So $d(P,y)=t$, the round gradient of
$d(P,\cdot)$ at $y$ is a positive multiple of $n$, and $P$ is smooth. Fix a unit $m\in\Pi$ with
$m\perp n_0$ and a small $\epsilon>0$, and let $n_1,\dots,n_4$ be the normalizations of
$\pm n_0\pm\epsilon m$. They positively span $\Pi$: for some $c_0>0$, every unit $u\in\Pi$ has
$\max_i\,n_i\cdot u\ge c_0$ (round inner product).

\emph{Step 4: families along an arc.} Let $\gamma(\sigma)$ be the round geodesic with
$\gamma(0)=y_0$ and $\gamma'(0)=W$, and let $n_i(\sigma)$ be the parallel transport of $n_i$; it
stays orthogonal to $\gamma'$. For a fixed small $\vartheta>0$ let
$n_i^\pm(\sigma)=\cos\vartheta\,n_i(\sigma)\pm\sin\vartheta\,\gamma'(\sigma)$. Put
$p_i(\sigma,\delta)=P(\gamma(\sigma),n_i(\sigma),R-\delta)$, and define $p_i^\pm(\sigma,\delta)$
in the same way with $n_i^\pm$. By continuity there is a box $|\sigma|,|\delta|,|s|\le b$ on
which every function $s\mapsto d(p,\gamma(s))$ of these families has second derivative in
$[-M,-m]$ with $0<m\le M<4m$, and its round gradient norm is at least $1/\sqrt2$. For the
untilted families, $d(p_i(\sigma,\delta),\gamma(s))$ equals $R-\delta$ with zero derivative at
$s=\sigma$. For each tilted family the derivative at $s=\sigma$ equals
$\pm\sin\vartheta\,|\nabla_{\rm round}d(p_i^\pm(\sigma,\delta),\cdot)|_{\gamma(\sigma)}$.
In particular it has the indicated sign and magnitude at least
$\sin\vartheta/\sqrt2$. Its magnitude need not be identical across the families.

\emph{Step 5: every point off a short arc is excluded by a ball containing the arc.} There are a
neighbourhood $U$ of $y_0$ and $\ell_0>0$ with the following property, uniformly in
$\ell<\ell_0$, where $E=\gamma([-\ell,\ell])$: every $y\in U\setminus E$ satisfies $d(p,y)>R$ for some $p$
with $E\subset B(p)$. Indeed, use the round metric here: let $\gamma(\sigma)$ be a nearest point of $E$ to $y$ and
$w=\exp^{-1}_{\gamma(\sigma)}y$ for the round exponential map. If $|\sigma|<\ell$ then $w\perp\gamma'(\sigma)$. Choose $i$ with
$n_i(\sigma)\cdot w\ge c_0|w|$; then $d(p_i(\sigma,0),y)\ge R+c_1|w|-C_2|w|^2>R$ for small
$|w|$. Also $d(p_i(\sigma,0),\gamma(s))<R$ for $s\ne\sigma$. Replacing $\delta=0$ by a small
$\delta>0$ puts all of $E$ inside the ball and keeps $y$ outside. If $\sigma=\ell$, the tangential
part of $w$ points outward. The tilted family $p_i^+(\ell,\cdot)$, with $i$ chosen for the normal
part of $w$, gives $n_i^+(\ell)\cdot w\ge c_0'|w|$, and $d(p_i^+(\ell,0),\gamma(s))<R$ for
$-\ell\le s<\ell$, since its derivative at $\ell$ is positive and its second derivative is
negative. Conclude as before. The case $\sigma=-\ell$ is symmetric. All constants come from the
box of Step 4, not from $\ell$. For $y$ in the compact set $\Sph^3\setminus U$, Step 2 gives
centres with $y_0\in B(p)$ and $y$ outside $\{d(p,\cdot)\le R\}$; these are open conditions.
Finitely many such centres cover $\Sph^3\setminus U$, and their balls share a neighbourhood
$V$ of $y_0$. Shrinking $\ell$ so that $E\subset U\cap V$ completes Step 5.
Shrink $\ell$ further if necessary so that $\ell<b$ and $2m\ell^2<b$; then all parameters
used in the next step lie in the box of Step 4, even for $n=2$.

\emph{Step 6: arbitrarily large minimal families.} Let $n\ge2$, let $t_1<\dots<t_n$ divide
$[-\ell,\ell]$ with spacing $\Delta$ (each $s\in[-\ell,\ell]$ within $\Delta/2$ of some
$t_j$), and choose $\zeta$ with $M\Delta^2/8<\zeta<m\Delta^2/2$, which is possible since $M<4m$.
For the foreground centres $q_j=p_1(t_j,-\zeta)$, Taylor's theorem gives
\[
R+\zeta-\tfrac M2(s-t_j)^2\le d(q_j,\gamma(s))\le R+\zeta-\tfrac m2(s-t_j)^2 .
\]
Hence every point of $E$ has $d(q_j,\cdot)>R$ for its nearest $t_j$, so the open sets
$\{d(q_j,\cdot)>R\}$ cover a neighbourhood $N$ of $E$. On the other hand,
$d(q_j,\gamma(t_k))<R$ for $k\ne j$. By Step 5 and compactness, finitely many centres
$b_1,\dots,b_L$ with $E\subset B(b_l)$ exclude every point of $\Sph^3\setminus N$. The family
$\{B(q_j)\}\cup\{B(b_l)\}$ has empty intersection. Every subfamily omitting some $B(q_k)$
contains $\gamma(t_k)$ in its intersection, so every infeasible subfamily contains all $n$
foreground balls. An infeasible subfamily of least size is minimally infeasible and has at
least $n$ members. As $n$ is arbitrary, $H_\tau(R)=\infty$.
\end{proof}

\paragraph{An explicit eight-event family.}
For $\pi/2<R\le2\pi\tau/3$, which are optical radii of slices just before the central one, we do
not know whether $H_\tau(R)$ is finite. The following elementary construction, which is verified
in Lean for the curve-length distance $d_\tau$ (\cref{sec:formal}), still gives a lower bound
there. For $R\le\pi/2$ it is superseded by \cref{thm:berger-infinite}, since its window lies
above $R_c$: with $u=1-\tau^2\le\frac7{16}$ the lower end $R=\frac\pi2\sqrt{1-u/3}$ has
$\varepsilon=\frac\pi2-R\le0.28u$, so $\tan2\varepsilon<0.6u<2aR$ and $\tan2R+2aR>0$ there.

\begin{proposition}\label{thm:berger}
Let $3/4\le\tau<1$ and
$\frac\pi2\sqrt{\frac{2+\tau^2}3}<R\le\frac{2\pi\tau}3$. Then $H_\tau(R)\ge8$.
\end{proposition}

\begin{proof}
Let $x_1=(1,0)$ and $x_k=\bigl(\frac i{\sqrt3},\sqrt{\frac23}\,\omega^{k-2}\bigr)$ for $k=2,3,4$,
$\omega=e^{2\pi i/3}$. A direct computation (also checked in Lean, \cref{sec:formal}) gives
$\ip{x_j}{x_k}=\pm\frac{i}{\sqrt3}$ for $j\ne k$, so
the $x_k$ form an orthonormal basis of $\R^4=\C^2$ whose Hermitian products are purely imaginary
of modulus $1/\sqrt3$. (Up to phases this is the symmetric informationally complete frame of a
qubit~\cite{Renes04}.) Consider the eight balls $B(\pm x_k,R)$.

\emph{Every seven meet.} If $B(-x_k,R)$ is omitted, the point $x_k$ lies in all the others: it
is the centre of $B(x_k,R)$, and for $j\ne k$, $\ip{\pm x_j}{x_k}=\pm\frac{i}{\sqrt3}$ or its
conjugate, so by \cref{lem:berger}(b)
$d_\tau(\pm x_j,x_k)\le\frac\pi2\sqrt{(2+\tau^2)/3}<R$. Omitting $B(x_k,R)$ is symmetric,
with $-x_k$.

\emph{All eight do not meet.} For a unit vector $y$, the real coordinates
$r_k=\mathrm{Re}\ip{x_k}{y}$ satisfy $\sum r_k^2=1$, so $|r_k|\ge\frac12$ for some $k$. For the
appropriate sign, $\mathrm{Re}\ip{\pm x_k}{y}\le-\frac12$, and by \cref{lem:berger}(a)
$d_\tau(\pm x_k,y)\ge\tau\arccos(-\frac12)=\frac{2\pi\tau}3\ge R$, so $y$ is not in that open ball.

The window contains $R=\pi/2$ because $\sqrt{(2+\tau^2)/3}<1$ and $\frac{2\pi\tau}{3}\ge\frac\pi2$.
\end{proof}

\paragraph{Mechanism.}
For $\tau=1$ the balls $B(o,\pi/2)$ and $B(-o,\pi/2)$ are disjoint open hemispheres. For
$\frac1{\sqrt2}\le\tau<1$ both contain every point $y$ with $\ip oy$ purely imaginary and nonzero,
by \cref{lem:berger}(b). By \cref{lem:berger-geo}(d) no point with $\ip oy$ real lies in both:
such a point lies in $B(o,\pi/2)$ exactly when $\ip oy>0$, and in $B(-o,\pi/2)$ exactly when
$\ip oy<0$. So the intersection lies in $\{\mathrm{Im}\ip oy\ne0\}$ and meets both of its
halves, and is therefore disconnected. The topological Helly bound $H\le d+2=5$ for families on
$\Sph^3$ whose intersections are all empty or contractible, which follows from the homological
arguments of~\cite{Helly30,Debrunner70}, therefore does not apply. \Cref{thm:berger-infinite} shows that on the central slice the
failure is complete: $H_\tau(\pi/2)=\infty$. The numerical values $D_{0.9}(i/\sqrt3)=1.5132$ and $D_{0.95}(i/\sqrt3)=1.5433$,
computed from the exact geodesic flow (\cref{sec:formal}), lie below the bound of
\cref{lem:berger}(b), as they must.

\begin{remark}\label{rem:berger-infinite}
Four questions remain open here. (i) Whether $H_\tau(R)$ is finite for $R\le R_c$: we expect so,
with $R_c$ the exact threshold, but do not prove it. (ii) Stretched fibres, $\tau>1$: we expect
$H_\tau(\pi/2)=\infty$ there as well. \Cref{lem:berger-geo} uses $a\ge0$, so the argument
above does not apply. (iii) Strong squashing, $\tau<1/\sqrt2$. (iv) Radii $R>\pi/2$ for
$\tau\ne1$. We also expect an analogue for time-dependent squashing
$g=\Omega^2\bigl(-d\eta^2+g_{\tau(\eta)}\bigr)$ with $\tau$ of class $C^3$,
$\frac1{\sqrt2}\le\tau(\eta)\le1$ on the observation interval and
$A=\int(\tau^{-2}-1)\,d\eta>0$ over it, with arrival time in place of distance and $-A$ in place
of $-a\pi/2$ in \cref{lem:berger-hess}. This needs more than a change of notation: arrival time
is not symmetric, and the reduction of \cref{prop:reduction} to equal balls no longer applies.
We do not treat it here.
\end{remark}

\section{Formal verification and computations}\label{sec:formal}

\paragraph{Lean.}
The results of \cref{sec:def,sec:sphere,sec:dS} and the main steps of \cref{sec:kasner} are
verified in Lean~4~\cite{Lean4} with Mathlib~\cite{Mathlib}. The development takes each causal
future in its conformal form as the definition of the model; for example, on the de Sitter slice
$\Sigma_T$ the future of $x$ is
$\{(\eta,y):\gd(T/\ell)\le\eta<\pi/2,\ |y|=1,\ \angle(x,y)\le\eta-\gd(T/\ell)\}$. It proves:
\begin{itemize}
\item \cref{prop:reduction} for such models, so that the causal Helly number equals the Helly
number of open balls of radius $\eta_+-\eta_0$;
\item \cref{thm:sphere} in all four regimes for every $d\ge2$, including \cref{lem:nearest} and
the infinite regime;
\item \cref{thm:dS} in all three phases, with $R(T)=\pi/2-\gd(T/\ell)$ and the threshold
$\frac\ell2\log\frac53$;
\item \cref{cor:emergent}: $\dot a>0$, the density, pressure and energy conditions from the
Friedmann and acceleration equations (taken as given), $R(t)=\sqrt2\arsinh e^{-t}$ as an improper
integral, and all four phases;
\item $h\ge n$ in \cref{thm:torus}, for the flat conformal model of the torus slice;
\item the open-hemisphere theorem in any finite-dimensional real inner product space: finitely many
unit vectors lie in an open hemisphere iff $0\notin\conv$, iff every subfamily of at most $\dim+1$ of them does;
\item a family of central-slice events has a common finite-time future iff the events lie in an
open hemisphere;
\item the causal Helly number of the central slice equals $5$, including the five-event witness of
\cref{cor:witness};
\item the algebraic core of \cref{thm:berger}: in real coordinates the four vectors $x_k$ are an
orthonormal basis of $\R^4$, their Hermitian products have imaginary part $\pm1/\sqrt3$, and every
unit vector has some $|\mathrm{Re}\ip{x_k}{y}|\ge\frac12$;
\item the algebraic steps of \cref{lem:berger-geo,lem:berger-hess,thm:berger-infinite}: the
fixed-modulus phase rate $h/k$ of \eqref{eq:phase-rate} from the four partial derivatives, the
identity $S^3(C-QS)+C^3(S+QC)=SC-Q(S^2-C^2)$ when $S^2+C^2=1$ with the resulting sign rule for the
horizontal Hessian, its central value $-Q$, and $\sin\pi+2a\frac\pi2\cos\pi=-a\pi<0$ for $a>0$;
\item for \cref{sec:kasner}, with the body $K_t$ defined as the union of reach sets of measurable
velocity selections, that is the open body $O$ of \cref{prop:torus-reduction} (so
\cref{lem:reach}(c) is not needed): that $O$ is open, that the support function of its closure is
as in \cref{lem:reach}(a), and that its closure is strictly convex; \cref{prop:torus-reduction}; the upper bound of \cref{lem:four}
for every symmetric convex body, and its lower bound for bodies squeezed between
$\sigma^{-1}\mathcal E$ and $\sigma\mathcal E$ with $\sigma\le1.01$; the sandwich of
\cref{lem:sandwich} with the weaker factor $\sigma=1+1/t$, which suffices since $\sigma<1.01$ at
all times used (the volume bound is replaced by an explicit point outside $K_t+\Lambda$); \cref{lem:two-sheet} for every open symmetric bounded
body with strictly convex closure and every lattice with a bounded fundamental domain; for every
$j\ge3$ both phases of \cref{thm:kasner}, $h_1=\infty$ on $I_j$ and $h_1=4$ on $I'_j$, with the
order and nonemptiness of the intervals; and \cref{prop:kasner-typical} in full, including the
Borel--Cantelli step for the surface measure on $S^2$;
\item that each model future above (the conformal futures of the round spheres, de Sitter space,
the emergent universe and the flat torus, and the Kasner reach sets) is exactly the set of
endpoints of future causal curves, a causal curve being a Lipschitz curve whose velocity lies in
the closed light cone almost everywhere;
\item for \cref{sec:berger}, with $d_\tau$ the infimum of $g_\tau$-lengths of $C^1$ curves on
$S^3$: \cref{lem:berger}; \cref{lem:berger-geo}(d) for real overlaps $x\ge0$; that the curves
\eqref{eq:berger-geo} are unit-speed solutions of the geodesic equation of $g_\tau$ in its constrained form on
$\Sph^3\subset\C^2$, with the partial
derivatives, signs and monotonicity of \cref{lem:berger-geo}(a); the existence and uniqueness of
$R_c$ in \cref{thm:berger-infinite} and the inequality and counting steps of its proof; and
\cref{thm:berger} (Helly number at least $8$ in the stated window).
\end{itemize}
There is no \texttt{sorry}, and \texttt{\#print\allowbreak{} axioms} reports only \texttt{propext},
\texttt{Classical.choice} and \texttt{Quot.sound}. Three facts are assumed rather than proved: that the Lipschitz causal curves above are the
causal curves of each Lorentzian metric (see~\cite[Theorem~2.12]{Minguzzi19}) and are unchanged
by a positive conformal factor~\cite{HawkingEllis};
path lifting from $T^3$ to $\R^3$; and that $d_\tau$ is the Riemannian distance of $g_\tau$. Also
not formalized are that $M_n$ in \cref{thm:torus} is a vacuum quotient of de Sitter space and
that the Kasner metric \eqref{eq:kasner} is Ricci-flat (both classical); the reduction of the
Einstein equations of \cref{cor:emergent} to the Friedmann and acceleration equations; the $C^1$
and $C^2_+$ regularity in \cref{lem:reach}(b), which the formal proofs of
\cref{lem:four,lem:two-sheet} do not need; and the steps of \cref{sec:berger} that use
minimizing geodesics, cut points or the exponential map of $g_\tau$: that every geodesic from $p$
has the form \eqref{eq:berger-geo}, \cref{lem:berger-geo}(b), (c) and (d) for $x<0$, the geometric part
of \cref{lem:berger-hess}, and the separation and arc construction in \cref{thm:berger-infinite}.

\begin{table}[ht]
\centering
\footnotesize
\begin{tabular}{>{\raggedright\arraybackslash}p{3.3cm}>{\raggedright\arraybackslash}p{4.3cm}>{\raggedright\arraybackslash}p{6.0cm}}
\toprule
statement & Lean file & theorem\\
\midrule
\cref{prop:reduction} & \lean{OpticalReduction} & \lean{causalHellyNumber_eq}\\
\cref{thm:sphere} & \lean{SphereCaps}, \lean{SphereCapsInfinite} & \lean{sphereHelly_eq_finrank}, \lean{sphereHelly_eq_finrank_succ}, \lean{sphereHelly_eq_top}, \lean{sphereHelly_eq_one}\\
\cref{thm:dS} & \lean{DeSitterPhases}, \lean{InfinitePhases}, \lean{DeSitter} & \lean{dSHelly_eq_top}, \lean{dSHelly_eq_five}, \lean{dSHelly_eq_four}, \lean{centralHelly_eq_five}\\
\cref{cor:emergent} & \lean{EmergentUniverse} & \lean{emHelly_eq_one}, \lean{emHelly_eq_top}, \lean{emHelly_eq_five}, \lean{emHelly_eq_four}\\
\cref{thm:torus}, $h\ge n$ & \lean{FlatTorusQuotient} & \lean{torus_le_causalHellyNumber}\\
\cref{lem:reach}(a) support function, (b) strict convexity & \lean{KasnerReachConvex} & \lean{CoeffHyp.inner_vmax}, \lean{strictConvex_closure_owin}\\
\cref{prop:torus-reduction} & \lean{KasnerReach} & \lean{windowHelly_iff}\\
\cref{lem:four} & \lean{KasnerLatticeHelly} & \lean{torusHelly_exact_four}\\
\cref{lem:two-sheet} & \lean{KasnerTwoSheet} & \lean{not_torusHelly_of_twoSheet}\\
\cref{lem:sandwich} & \lean{KasnerReach} & \lean{owin_sandwich_out}, \lean{owin_sandwich_in}\\
\cref{thm:kasner} & \lean{KasnerInfinite} & \lean{kasner_switching}\\
\cref{prop:kasner-typical} & \lean{KasnerTypicalAE} & \lean{kasner_ae_eventually_four}\\
causal curves & \lean{SphereDifferential}, \lean{KasnerCausalCurves}, \lean{FlatTorusCausalCurves} & \lean{mem_modelFuture_iff_derivCurve}, \lean{curveReach_kasner}, \lean{mem_torusCurveFuture_iff_model}\\
\cref{lem:berger} & \lean{BergerDistance} & \lean{lemma61a}, \lean{lemma61b}\\
\cref{lem:berger-geo}(a), (d), $x\ge0$ & \lean{BergerPhase}, \lean{BergerGeodesic}, \lean{BergerDistance} & \lean{lemma62a_signs}, \lean{berger_geo}, \lean{lemma62d_nonneg}\\
\cref{thm:berger-infinite}, $R_c$ & \lean{BergerInfinite} & \lean{threshold}\\
\cref{thm:berger} & \lean{BergerWitness} & \lean{prop65}\\
\bottomrule
\end{tabular}
\caption{Where each step is proved. Files are in the directory \texttt{CausalHellyDeSitter} of the
Lake project \texttt{causal-helly-de-sitter-lean}; theorem names are given without namespaces.}
\label{tab:lean}
\end{table}

\paragraph{Versions and audit.}
Lean \lean{v4.31.0-rc1}; Mathlib at commit
\[\texttt{0ed37c9258f123a2c76a2175596f75c2bd50f941}.\]
The \href{https://github.com/jjtripodo-lgtm/causal-helly-de-sitter-lean/tree/72d4eab2dd28ffd5cb67c9cc3ef3b385cd45e9d3}{public Lean companion (commit \texttt{72d4eab2})} contains the 32 source modules for this paper.
From a fresh checkout, \texttt{lake build} builds the default target \lean{CausalHellyDeSitter};
\texttt{lake env lean AxiomAudit.lean} reports the axioms of 400 paper-specific declarations,
including every theorem in \cref{tab:lean}. The 1 December 2026 release replay completed
$2{,}806$ Lake jobs and reported only \lean{propext}, \lean{Classical.choice} and \lean{Quot.sound}.

\paragraph{Computations.}
The exact identities used above (simplex distances, the threshold $\frac\ell2\log\frac53$, the
Einstein--radiation identities of \cref{cor:emergent}, and the strict angular inequalities of the
infinite-regime construction for $n\le2048$) are checked by a short script in exact rational
arithmetic where possible. A second script integrates the geodesic flow of $g_\tau$ in closed
form, computes $D_\tau$ by shooting and Newton refinement, validates it against the round formula
and the bounds of \cref{lem:berger}, and checks the Gram matrix and windows of
\cref{thm:berger}. A third script checks the statements of \cref{sec:berger} for constant
$\tau\in[1/\sqrt2,1)$: formula \eqref{eq:berger-geo} against direct integration of the
cogeodesic flow (error below $10^{-12}$), \cref{lem:berger-geo}(d) on a dense grid of
geodesics, the central Hessian $-a\pi/2$ of \cref{lem:berger-hess} by inverse shooting (agreement
to about $10^{-5}$), and the values of $R_c$. The proofs in this paper do not depend on these computations; they are
consistency checks.

\paragraph{Provenance.}
John Tripodo directed the project. AI systems contributed to the mathematics, the manuscript,
the computations, the Lean formalization and internal checks. The Lean results are stated above;
no independent human referee report is claimed.

\section{Discussion}

The causal Helly number packages a familiar fact of de Sitter physics, that before the central
slice two antipodal observers' optical balls overlap and the slice is ``more than a hemisphere
across'', into a sharp combinatorial transition: from no local certificate at all to
certificates of size $5$, then $4$. Two features seem worth stressing. First, the transition is
not tied to contraction or to vacuum: it is controlled by the optical radius alone, and occurs in
an everywhere-expanding universe with radiation. Second, in the toy model of \cref{sec:berger} the finite value on the
central slice is fragile under anisotropy: an arbitrarily small squashing of the Hopf fibres makes it infinite.
The Kasner torus adds a third feature: with a fixed experiment duration, $h_1$ need not have a
final phase at all, and in vacuum it can keep returning to $\infty$.

Natural open problems are the finite side $R\le R_c$ and the stretched case $\tau>1$ for Berger
spheres (\cref{rem:berger-infinite}), the behaviour of
$h$ under general (non-homogeneous) perturbations of de Sitter data, the value of $h_1$ on the
Kasner torus at the times not covered by \cref{thm:kasner}, and versions with a bound on signal
energy.

\paragraph{Relation to the literature.}
Helly's theorem~\cite{Helly23} and its many relatives are surveyed
in~\cite{DGK63,ADS17}. The open-hemisphere theorem is due to Gordan~\cite{Gordan1873} and
Carath\'eodory~\cite{Caratheodory11}. The finite regimes of \cref{thm:sphere} are due to
Robinson~\cite{Robinson42} and Molnár~\cite{Molnar57}, for closed caps, as explained after the
statement in the introduction; Helly theorems for strongly convex spherical sets are due to
Baker~\cite{Baker67}. Topological Helly theorems are due to Helly~\cite{Helly30} and
Debrunner~\cite{Debrunner70}, with Betti-number versions in~\cite{GPPTW15}.
The optical reduction is an instance of the standard relation between
Lorentzian causality and spatial distance; for the stationary Fermat framework,
see~\cite{CJS11}. Kasner's vacuum solutions are from~\cite{Kasner21};
for light propagation in Bianchi I geometries, see~\cite{FPU15}.
The contribution in that setting is the recurrent fixed-duration Helly switching
on one torus and its contrast with the almost-everywhere eventual value $4$.
The de Sitter and radiation phase diagrams apply the spherical geometry to
known cosmologies; the flat-quotient construction uses a circular covering obstruction.
Berger spheres go back to~\cite{Berger61}, and their cut loci to~\cite{Sakai81}.
Our infinite-Helly construction uses that geometry, rather than claiming a new
cut-locus description.

\clearpage
\appendix
\section{Exact values}\label{app:values}

\paragraph{Thresholds.}
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
quantity & exact & numerical\\
\midrule
$\arccos\frac14$ & & $1.318116$\\
$T$ with $R(T)=\arccos\frac14$ & $\frac\ell2\log\frac53=\ell\artanh\frac14=\ell\arsinh\frac1{\sqrt{15}}$ & $0.255413\,\ell$\\
$t_\pi$ in \cref{cor:emergent} & $-\log\sinh(\pi/\sqrt2)$ & $-1.516463$\\
$t_{\pi/2}$ & $-\log\sinh(\pi/(2\sqrt2))$ & $-0.302777$\\
$t_*$ in \cref{cor:emergent} & $-\log\sinh(\arccos(\frac14)/\sqrt2)$ & $-0.070440$\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{The squashed threshold of \cref{thm:berger-infinite}.}
$R_c$ is the root of $\tan2R+2(\tau^{-2}-1)R=0$ in $(\frac\pi4,\frac\pi2)$; slices with
$0\le\eta_0<\frac\pi2-R_c$ have $h=\infty$. The last column is the window of
\cref{thm:berger}, which lies above $R_c$ in every row where the proposition applies.
\begin{center}
\begin{tabular}{@{}ccccc@{}}
\toprule
$\tau$ & $a=\tau^{-2}-1$ & $R_c$ & $\frac\pi2-R_c$ & window of \cref{thm:berger}\\
\midrule
$1/\sqrt2$ & 1 & 1.014379 & 0.556417 & --- (\cref{thm:berger} assumes $\tau\ge\frac34$)\\
0.75 & 0.777778 & 1.058329 & 0.512467 & $(1.45175,1.57080]$\\
0.80 & 0.562500 & 1.120679 & 0.450117 & $(1.47354,1.67552]$\\
0.90 & 0.234568 & 1.297414 & 0.273383 & $(1.52024,1.88496]$\\
0.95 & 0.108033 & 1.421773 & 0.149023 & $(1.54506,1.98968]$\\
0.99 & 0.020304 & 1.539577 & 0.031219 & $(1.56558,2.07345]$\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{Simplex distances.}
For a regular simplex $p_0,\dots,p_m$ inscribed in $\Sph^{m-1}$, $\ip{p_i}{p_j}=-\frac1m$ for
$i\ne j$, $\sum p_i=0$, and the nearest point of the facet opposite $p_j$ is $-p_j/m$. Hence the
$d+2$ regime is exactly $0\le c=\cos R<\frac1{d+1}$; at $R=\arccos\frac1{d+1}$ the value is
still $d+1$.

\paragraph{The frame of \cref{thm:berger}.}
With $x_1=(1,0)$ and $x_k=(\frac i{\sqrt3},\sqrt{\frac23}\omega^{k-2})$,
$\ip{x_j}{x_k}=\frac13+\frac23\omega^{k-j}$ for $2\le j<k$, which is $\frac i{\sqrt3}$ when
$k-j=1$ and $-\frac i{\sqrt3}$ when $k-j=2$, and
$\ip{x_1}{x_k}=\frac i{\sqrt3}$. The window of \cref{thm:berger} and the computed distances are:
\begin{center}
\begin{tabular}{@{}cccc@{}}
\toprule
$\tau$ & lower end $\frac\pi2\sqrt{(2+\tau^2)/3}$ & upper end $\frac{2\pi\tau}3$ & computed $D_\tau(i/\sqrt3)$\\
\midrule
0.75 & 1.45175 & 1.57080 & 1.40912\\
0.80 & 1.47354 & 1.67552 & 1.44590\\
0.90 & 1.52024 & 1.88496 & 1.51324\\
0.95 & 1.54506 & 1.98968 & 1.54331\\
0.99 & 1.56558 & 2.07345 & 1.56551\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{Berger geodesics.}
For the computations we use the closed form of unit-speed $g_\tau$-geodesics from $p=(1,0)$: the
Hermitian first coordinate is
$z(t)=\bigl(\cos mt-i\frac{\tau\cos\chi}{m}\sin mt\bigr)e^{ict}$ with
$m=\sqrt{\sin^2\chi+\tau^2\cos^2\chi}$ and $c=(\tau^2-1)\cos\chi/\tau$, where $\chi$ is the angle of
the initial velocity with the Hopf fibre (in the $g_\tau$-normalisation), so $\chi=\pi/2$ gives a
horizontal great circle. This is \eqref{eq:berger-geo} with the opposite orientation of the
fibre. $D_\tau(z)$ is the
least $t$ reaching a point with first coordinate $z$.

\end{document}